\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Uniform semiclassical Gram matrices in a Lorentzian group-averaging quotient},pdfauthor={Atsuo Sadahiro},pdfsubject={Semiclassical Gram matrices in a one-Haar mathematical quotient},pdfkeywords={Lorentz group, group averaging, semiclassical states, Gram matrices, conformal partial waves}}

\title{Uniform semiclassical Gram matrices\\in a Lorentzian group-averaging quotient}
\author{Atsuo Sadahiro}
\date{28 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a prescribed family of finite-harmonic test states for four
scalar principal-series representations of $\mathrm{PSL}(2,\mathbb C)$,
equipped with a single Haar-averaged inner product. For every target $A$
in a fixed compact five-dimensional ball of positive definite trace-three
matrices, the normalized quotient states obey
$\|(O_{ij}-N^2A_{ij})\psi_{N,A}\|_\eta\le CN^{3/2}$ for all six
Lorentzian Gram insertions, with a common constant and threshold. We prove
positivity by orbit factorization, establish a common operator domain,
and derive the estimate using compact orbit lifts, a uniform cross-ratio
chart and an $H^{10}$ bound for the tail of the original angular cutoff.
The numerical means are eventually positive definite, their relative
fluctuations are $O(N^{-1/2})$, and their normalized shape map converges
to the identity in $C^1$ at the same rate. It is consequently injective
for large $N$ and realizes every fixed strict interior target uniquely
within the prescribed family. We further identify the mathematical
quotient with the full-spin conformal partial-wave space, fix the
literal sewn-coefficient Parseval normalization, and transfer the Gram
actions on the original common domain. Reflection parity does not imply
scalar internal spin: we construct an even semiclassical family, prove
that the scalar sector is proper, and state the remaining conditions for
scalar-projected residual control. No additional physical source
identification is assumed.
\end{abstract}
\vspace{4pt}
\noindent\textbf{Keywords:} group averaging; Lorentzian Gram operators;
semiclassical geometry; conformal harmonic analysis; operator domains.

\clearpage
\tableofcontents
\clearpage

% BEGIN introduction.tex
\section{Introduction}\label{intro:section}

A semiclassical geometric state must control several quantities that need
not commute. In a noncompact group-averaging construction, this question is
also tied to convergence, the null space of the averaged form, and the
domain of the induced observables. A sharply localized function before
averaging need not by itself solve any of those problems. The present paper
constructs a prescribed family of actual finite-harmonic test states for
which these analytic and geometric questions can be answered together.

Our setting is the diagonal action of $G=\mathrm{PSL}(2,\mathbb C)$ on four
copies of its boundary sphere, with scalar principal-series labels
$\rho_i>0$. We use one Haar average, an explicitly normalized external label
measure, and the completion of the resulting positive quotient. The six
observables are the Lorentzian Gram insertions
$O_{ij}=K_i\cdot K_j-J_i\cdot J_j$ for $1\le i<j\le3$, with the diagonal
convention $O_{ii}=K_i^2-J_i^2-I=\rho_i^2$. The target shapes range over the
entire fixed five-dimensional compact ball
\begin{equation}\label{intro:target}
 \mathcal K=\left\{A_0+H:H=H^T,\ \operatorname{tr}H=0,
                         \ \|H\|_F\le\frac1{24}\right\},
 \qquad A_0=\frac43I-\frac13ee^T,\quad e=(1,1,1)^T.
\end{equation}
Every matrix in this set is positive definite and has trace three.

The main result constructs, from profiles fixed once for all $N$ and $A$,
normalized quotient vectors $\psi_{N,A}$ with finite angular cutoff $N^3$
and proves
\begin{equation}\label{intro:main-rate}
 \sup_{A\in\mathcal K}
 \big\|(O_{ij}-N^2A_{ij})\psi_{N,A}\big\|_\eta
 \le CN^{3/2},\qquad 1\le i\le j\le3.
\end{equation}
The threshold and constant are common to all six entries and all targets.
The underlying construction localizes in a moving cross-ratio chart on
scale $N^{-1/2}$, uses compact orbit support before averaging, and applies
the original angular projector once. Its proof derives the horizontal
operators on that compact lift, identifies their leading symbol at the
prescribed classical center, and transfers the estimate to the finite
harmonic state through an $H^{10}$ tail bound.

The numerical mean $M_N=(\langle O_{ij}\rangle)$ is eventually positive
definite, its trace scale is $S_N=\operatorname{tr}M_N/3=N^2+O(N)$, and the
relative Hilbert-space fluctuation is $O(N^{-1/2})$. The shape map
$B_N=M_N/S_N$ satisfies the stronger estimate
\begin{equation}\label{intro:c1-rate}
 \|B_N-\mathrm{id}\|_{C^1(\mathcal K)}\le CN^{-1/2}.
\end{equation}
It is therefore eventually injective and bi-Lipschitz onto its image.
Every fixed strict interior target has a unique preimage within this
prescribed family for sufficiently large $N$. These statements use the
same projected states as \eqref{intro:main-rate}. The derivative argument
distinguishes ambient differentiation at fixed spectral labels from the
transported derivative in a moving chart; the distinction is necessary
for the claimed rate.

We also identify the whole mathematical quotient with the full
principal-series conformal partial-wave space. This is an exact comparison
of the original averaged form and its operators, including all internal
integer spins. We fix the normalization of the literal sewn coefficients,
prove their Parseval identity, and transfer the six Gram actions on the
original common domain. The resulting full-spin representation preserves
\eqref{intro:main-rate} exactly. Projection to internal spin zero is an
additional operation. We prove that this projection is proper even within
the reflection-even sector and quantify its distance from the original
unsymmetrized family. We give an explicit sufficient criterion for a
projected semiclassical family, without claiming that the criterion has
been verified.

\subsection{Relation to previous work}

Semiclassical tetrahedra and small relative geometric uncertainties are
established subjects. Rovelli and Speziale constructed semiclassical
tetrahedral states~\cite{RovelliSpeziale2006}; Livine and Speziale developed
coherent intertwiners and analyzed their geometric semiclassical
behavior~\cite{LivineSpeziale2007}. Holomorphic intertwiner coordinates and
the cross-ratio description of tetrahedral shape appear in
Freidel, Krasnov and Livine~\cite{FreidelKrasnovLivine2010}.
The broader area-normal description of quantum polyhedra is treated by
Bianchi, Don\`a and Speziale~\cite{BianchiDonaSpeziale2011}.
Lorentzian coherent invariant tensors and their asymptotics are studied by
Don\`a, Fanizza, Martin-Dussaud and Speziale~\cite{DonaEtAl2022}.
Accordingly, neither geometric coherent states nor the inverse-square-root
relative uncertainty scale is presented here as a new general principle.
Our object is the specific uniform construction and its domain and
representation control in the quotient defined below.

Group averaging and its relation to constraint quantization have an
established framework~\cite{GiuliniMarolf1999}. Convergence for de Sitter
free fields, including smooth multiparticle states, was studied in
Ref.~\cite{MarolfMorrison2009}. Positivity must be checked
for the actual representation and test space, not inferred from the name
of the procedure. The recent work of Marolf and Yu addresses positivity
for de Sitter group averaging under explicit convergence conditions and
also reports negative norms for some smaller-weight
classes~\cite{MarolfYu2026}. In particular, their tempered-representation
result in Section~5.1 overlaps the four-scalar principal-series regime
considered here, without by itself identifying our test domain and
normalization. The present positivity proof is a direct
orbit-factorization calculation for four scalar sphere representations;
it is not a claim of a general new positivity theorem.

The representation-theoretic comparison uses the established
$SL(2,\mathbb C)$ Clebsch--Gordan and Racah analysis of
Ismagilov~\cite{Ismagilov2007} and Derkachov and
Spiridonov~\cite{DerkachovSpiridonov2019}, together with the
principal-series conformal harmonic analysis of Karateev, Kravchuk and
Simmons-Duffin~\cite{KarateevKravchukSimmonsDuffin2019}.
The scalar Type-I Racah kernels of Krasnov and Louko~\cite{KrasnovLouko2006}
provide a useful normalization comparison for the spin-zero channel.
The source completeness theorem is an explicit input, as presented by
Karateev, Kravchuk and Simmons-Duffin, who refer to the classical
treatment of Dobrev et al.~\cite{DobrevEtAl1977}. Our additional
work identifies its quotient norm, literal coefficients and operator
domains with the original one-Haar construction. We do not infer full
spin completeness from a scalar kernel alone.

Lorentzian Barrett--Crane models provide related geometric and
representation-theoretic motivation~\cite{BarrettCrane2000}, and
integrability of relativistic spin networks is a separate established
problem~\cite{BaezBarrett2001}. Group field theory realizations can impose
simplicity, covariance, left invariance and additional source constraints
in a specific order~\cite{JercherOritiPithis2022Cosmology,JercherOritiPithis2022Causal}.
Those choices do not follow solely from a unitary identification of the
mathematical quotient used here. We therefore state the physical boundary
of the result explicitly in Section~\ref{discussion:section}.

\subsection{Structure of the argument}

Section~\ref{core:model} fixes the action, measures, positive quotient and
common domain. Section~\ref{core:family-section} constructs the entire target
geometry and the prescribed state family. The subsequent core proof
establishes Theorem~\ref{core:uniform-theorem} by compact horizontal
reduction and a quantitative projection-tail estimate.
Section~\ref{cons:section} derives the numerical geometry, covariance
bounds, spectral-support controls and the four-leg numerical inertia.
Section~\ref{reg:section} proves \eqref{intro:c1-rate}.
Section~\ref{native:section} gives the full-spin unitary comparison,
operator transfer and scalar-projection analysis. All target-dependent
estimates are uniform on the originally specified set \eqref{intro:target}.

% END introduction.tex

% BEGIN core_proof.tex
% Core mathematical proof for the publication manuscript.
% Source integration: RC4 v0.2.46, Sections 2--4 and Appendix A.
% This is an \input fragment; the parent supplies the document class and theorem environments.

\section{The one-Haar model and its common domain}
\label{core:model}

\subsection{Representation and measure conventions}

Let \(Q=(S^2)^4\), and give each sphere its probability measure:
\begin{equation}
 dm(q)=\prod_{i=1}^4\frac{d\Omega(q_i)}{4\pi},
 \qquad \int_{S^2}d\Omega=4\pi .
 \label{core:sphere-measure}
\end{equation}
The group is \(G=\mathrm{PSL}(2,\mathbb C)\), acting diagonally by
Möbius transformations.  We use the stereographic coordinate
\(z=(n_x+in_y)/(1-n_z)\); expressions at infinity are understood in
the other sphere chart.  For a determinant-one lift
\(g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\), set
\begin{equation}
 \delta(g,z)=\frac{|az+b|^2+|cz+d|^2}{1+|z|^2}.
 \label{core:delta}
\end{equation}
This is independent of the two possible lifts of \(g\).  Directly from
the Möbius derivative and the norm of the vector \((z,1)\),
\begin{equation}
 d\Omega(gn)=\delta(g,n)^{-2}d\Omega(n),\qquad
 \delta(gh,n)=\delta(g,hn)\delta(h,n).
 \label{core:cocycle}
\end{equation}
For \(\rho=(\rho_1,\ldots,\rho_4)\in(0,\infty)^4\), the scalar
principal-series action on \(L^2(Q,dm)\) is the inverse action
\begin{equation}
 (T_\rho(g)u)(q)=
 \prod_{i=1}^4\delta(g^{-1},q_i)^{-1+i\rho_i}
 u(g^{-1}q_1,\ldots,g^{-1}q_4).
 \label{core:action}
\end{equation}
Equation~\eqref{core:cocycle} proves both
\(T_\rho(g)T_\rho(h)=T_\rho(gh)\) and unitarity.

Write \(K_c=\mathrm{PSU}(2)\), with Haar mass one, and
\(a_r=\operatorname{diag}(e^{r/2},e^{-r/2})\).  The Haar normalization
throughout the paper is
\begin{equation}
 \int_G f(g)\,dg=
 \frac{2}{\pi}\int_0^\infty\sinh^2 r\,dr
 \int_{K_c}\!\!dk_1\int_{K_c}\!\!dk_2\,
 f(k_1a_rk_2).
 \label{core:haar}
\end{equation}
This formula is meant for nonnegative measurable or integrable \(f\).
The correspondingly normalized measure on \(\mathrm{SL}(2,\mathbb C)\)
pushes forward to \(dg\); no further factor of two occurs.

We record a coordinate form that fixes all subsequent coarea constants.
If \((z_1,z_2,z_3)=(g0,g1,g\infty)\), then
\begin{equation}
 dg=\frac{1}{4\pi^4}
 \frac{d^2z_1\,d^2z_2\,d^2z_3}
 {|z_1-z_2|^2|z_2-z_3|^2|z_3-z_1|^2}.
 \label{core:haar-triples}
\end{equation}
Here \(d^2z=d(\operatorname{Re}z)d(\operatorname{Im}z)\).
For completeness, the quotient by \(K_c\) is hyperbolic three-space
of curvature \(-1\), and \eqref{core:haar} is
\(dg=(2\pi^2)^{-1}d\operatorname{vol}_{\mathbb H^3}\,dk\).
In a local matrix lift
\(g=I+\left(\begin{smallmatrix}u&v\\w&-u\end{smallmatrix}\right)+O(2)\),
its PSL density is
\(\pi^{-4}d^2u\,d^2v\,d^2w\).
Indeed, if
\(X=\tfrac12\sum_j(\beta_j+i\vartheta_j)\sigma_j\), the real matrix
Jacobian is \(1/16\); normalized SU(2) Haar has local density
\(d^3\vartheta/(16\pi^2)\), and the two local sheets double this compact
density on PSU(2).  The local hyperbolic density is \(d^3\beta\).
Finally the first-order map to
\((z_1,z_2,1/z_3)=(v,1+2u+v-w,w)+O(2)\) has real Jacobian \(4\).
The ratio of differentials in \eqref{core:haar-triples} is Möbius
invariant, so this local calculation determines its global constant.

The external label measure is part of the model:
\begin{equation}
 d\Pi(\rho)=\prod_{i=1}^4 4\rho_i^2\,d\rho_i .
 \label{core:label-measure}
\end{equation}
No identification of this convention with an additional physical
source measure is needed below.  Our inner products are antilinear in
the first argument.  The one-Haar form is
\begin{equation}
 \eta_\rho(u,v)=\int_G
       \langle u,T_\rho(g)v\rangle_{L^2(Q,dm)}\,dg,\qquad
 \eta(u,v)=\int d\Pi(\rho)\,\eta_\rho(u_\rho,v_\rho).
 \label{core:eta-definition}
\end{equation}

\begin{definition}[Original smooth and finite-harmonic domains]
\label{core:domain-definition}
The space \(\mathcal D_{\mathrm{sm},c}\) consists of fields \(u(\rho,q)\)
whose zero extensions to \(\mathbb R^4\times Q\) are smooth and have
spectral support in a box \([0,R]^4\), for some finite \(R\).
In particular they are flat at each face \(\rho_i=0\); their support
need not be separated from those faces.  Define \(\mathcal D_{R,L}\)
by requiring, in addition, an expansion
\begin{equation}
 u(\rho,q)=
 \sum_{\substack{0\le j_i\le L\\-j_i\le m_i\le j_i}}
 f_{\mathbf j,\mathbf m}(\rho)
       \prod_{i=1}^4Y_{j_im_i}(q_i),
 \qquad
 \mathcal D_{\mathrm{fin}}=\bigcup_{R,L}\mathcal D_{R,L},
 \label{core:finite-domain}
\end{equation}
with the same support and flatness conditions on every coefficient.
There is no parity, fourth-leg, or diagonal-rotation restriction.
\end{definition}

\subsection{Positive orbit factorization}

Let \(Q_*\) be the full-measure open subset of pairwise distinct ordered
configurations, and put \(Z=\mathbb C\setminus\{0,1\}\).  An ordered triple
of distinct points determines exactly one projective transformation.
Consequently
\begin{equation}
 (g,w)\longmapsto g\,s(w),\qquad
 s(w)=(0,1,\infty,w),
 \label{core:orbit-chart}
\end{equation}
is a diffeomorphism from \(G\times Z\) to \(Q_*\).
With quotient measure \(d^2w\), the exact coarea density is
\begin{equation}
 \begin{split}
 dm&=J(g,w)\,dg\,d^2w,\\
 J(g,w)&=\frac{1}{(1+|w|^2)^2}
             \prod_{i=1}^4\delta(g,s_i(w))^{-2}.
 \end{split}
 \label{core:canonical-density}
\end{equation}
For example, using \eqref{core:haar-triples} and
\(dm_{S^2}=d^2z/[\pi(1+|z|^2)^2]\), the triangular four-point
Jacobian gives
\[
 J=4|z_{12}z_{23}z_{31}|^2 |cw+d|^{-4}
                 \prod_{i=1}^4(1+|z_i|^2)^{-2}.
\]
The first three factors reduce to
\(\tfrac14\prod_{i=1}^3\delta(g,s_i)^{-2}\), and the fourth is
\((1+|w|^2)^{-2}\delta(g,w)^{-2}\), proving
\eqref{core:canonical-density}.  With quotient area \(d\Omega_w\) of
mass \(4\pi\), the same product measure instead has
\(J=\tfrac14\prod_i\delta^{-2}\).

Define
\begin{equation}
 \begin{split}
 (W_\rho u)(g,w)&=\sqrt{J(g,w)}e^{i\theta_\rho(g,w)}u(gs(w)),\\
 \theta_\rho(g,w)&=\sum_i\rho_i\log\delta(g,s_i(w)),\\
 I_\rho u(w)&=\int_G(W_\rho u)(g,w)\,dg .
 \end{split}
 \label{core:orbit-transform}
\end{equation}
The last integral is justified in the next proposition.
The first map is unitary from auxiliary \(L^2(Q,dm)\) onto
\(L^2(G\times Z,dg\,d^2w)\), and the cocycle gives
\begin{equation}
 W_\rho T_\rho(h)=L_hW_\rho,\qquad
 (L_hF)(g,w)=F(h^{-1}g,w).
 \label{core:intertwining}
\end{equation}
In particular the positive phase in \(W_\rho\), and the negative phase
in its inverse, are fixed by \eqref{core:action}.

\begin{proposition}[One-Haar positivity and the absolute integration bound]
\label{core:eta-factorization}
For bounded measurable \(u,v\) on \(Q\), the group-and-configuration integral
defining \(\eta_\rho(u,v)\) is absolutely convergent, uniformly in real
\(\rho\), and
\begin{equation}
 \begin{split}
 \int_G\int_Q
 |u(q)|\,|T_\rho(g)v(q)|\,dm(q)\,dg
 &\le C_{\mathrm{av}}\|u\|_\infty\|v\|_\infty,
 \qquad C_{\mathrm{av}}=\frac{\pi^3}{15},\\
 \eta_\rho(u,v)&=\int_Z
        \overline{I_\rho u(w)}I_\rho v(w)\,d^2w,\\
 \|I_\rho u\|_{L^2(Z)}&\le\sqrt{C_{\mathrm{av}}}\|u\|_\infty .
 \end{split}
 \label{core:eta-bound}
\end{equation}
The orbit integrals exist absolutely almost everywhere.  These
statements hold in any smooth orbit section when its exact coarea
density is used.
\end{proposition}

\begin{proof}
For the Cartan parameter \(r\), normalized integration over one sphere
gives
\[
 \int_{S^2}\delta(g^{-1},n)^{-1}\frac{d\Omega(n)}{4\pi}
 =\frac12\int_{-1}^1\frac{dt}{\cosh r+t\sinh r}
 =\frac r{\sinh r}.
\]
Real labels affect only the phase.  The first estimate therefore follows
from \eqref{core:haar} and
\begin{equation}
 \frac2\pi\int_0^\infty\frac{r^4}{\sinh^2r}\,dr
 =\frac2\pi\,3\zeta(4)=\frac{\pi^3}{15}.
 \label{core:radial-integral}
\end{equation}
The evaluation is elementary: the nonnegative expansion
\(\sinh^{-2}r=4\sum_{m\ge1}m e^{-2mr}\) permits termwise integration.

To justify factorization in the correct order, first set all labels to
zero and \(u=v=1\), which is allowed for this auxiliary estimate.
Put \(B(g,w)=\sqrt{J(g,w)}\).  The group is unimodular because its
semisimple Lie algebra has trace-free adjoint maps.  Tonelli's theorem,
followed by the measure-preserving substitution \(k=h^{-1}g\), gives
\begin{equation}
 \int_Z\left(\int_G B(g,w)\,dg\right)^2d^2w
 =
 \int_Z\int_G\int_G B(g,w)B(h^{-1}g,w)\,dh\,dg\,d^2w
 =C_{\mathrm{av}}.
 \label{core:tonelli}
\end{equation}
The final equality is precisely the preceding nonnegative
group-and-configuration computation after the coarea change.
Thus \(\int B\,dg\) is finite almost everywhere and belongs to \(L^2(Z)\).
Since \(|W_\rho u|\le\|u\|_\infty B\), both orbit integrals and their
product now have an integrable absolute majorant.  Complex-valued
Fubini and \eqref{core:intertwining} yield
\[
 \begin{split}
 \eta_\rho(u,v)
 &=\int_Z\int_G\int_G
   \overline{W_\rho u(g,w)}\,W_\rho v(h^{-1}g,w)
       \,dh\,dg\,d^2w\\
 &=\langle I_\rho u,I_\rho v\rangle_{L^2(Z)} .
 \end{split}
\]
The norm bound follows from \eqref{core:tonelli}.  The same argument in
another section uses only its density transformation and cocycle, so
the last assertion follows as well.
\end{proof}

Integrating \eqref{core:eta-bound} against \(d\Pi\) defines a positive
semidefinite form on \(\mathcal D_{\mathrm{sm},c}\); a label box has
measure \((4R^3/3)^4\).  Write \(\mathcal H_\eta\) for the completion of
this test space modulo its null space.  The null space is exactly
\(\ker I\), where \(Iu(\rho,w)=I_\rho u_\rho(w)\).
Moreover,
\begin{equation}
 \mathcal H_\eta \simeq
 L^2\bigl((0,\infty)^4\times Z,d\Pi(\rho)\,d^2w\bigr).
 \label{core:eta-completion}
\end{equation}
To see surjectivity after completion, take
\(f\in C_c^\infty((0,\infty)^4\times Z)\) and
\(a_G\in C_c^\infty(G)\) with \(\int a_G\,dg=1\).
The inverse transform of \(a_G(g)f(\rho,w)\), extended by zero, is a
smooth compact-flat test: its configuration support is compactly
contained in \(Q_*\).  Its orbit integral is \(f\).
Such \(f\)'s are dense in the displayed \(L^2\) space.

\begin{remark}
The norm in \eqref{core:eta-completion} is the form's own quotient norm.
The proof does not assert that \(I\) is bounded on auxiliary \(L^2(Q)\),
or that the form is the quadratic form of a bounded operator there.
In particular an auxiliary \(L^2\) limiting argument cannot replace
the absolute estimates in Proposition~\ref{core:eta-factorization}.
\end{remark}

\subsection{The six Gram operators on the original common domain}

For \(b\in\mathbb R^3\), let
\[
 R_b=(b\times n)\cdot\nabla_{S^2},\qquad
 X_b=(b-(b\cdot n)n)\cdot\nabla_{S^2}.
\]
Differentiating \eqref{core:action}, with
\(T(\exp(tB_b))=e^{-itK_b}\), gives
\begin{equation}
 J_b=-iR_b,\qquad
 K_b=-iX_b+i(b\cdot n)+\rho(b\cdot n).
 \label{core:generators}
\end{equation}
For the boost with forward field \(X_{e_z}\), the action is \(z\mapsto
e^t z\), and
\(\delta(\exp(tB_z),n)=\cosh t+n_z\sinh t\), which also checks the sign.

The identities \(\operatorname{div}R_b=0\) and
\(\operatorname{div}X_b=-2b\cdot n\) show symmetry on \(C^\infty(S^2)\).
Writing sums over the three coordinate axes, one obtains
\begin{equation}
 \begin{gathered}
 [J_a,J_b]=i\epsilon_{abc}J_c,\qquad
 [J_a,K_b]=i\epsilon_{abc}K_c,\qquad
 [K_a,K_b]=-i\epsilon_{abc}J_c,\\
 J^2=-\Delta_{S^2},\qquad
 K^2=-\Delta_{S^2}+1+\rho^2 .
 \end{gathered}
 \label{core:casimir}
\end{equation}
For the last identities, use
\(\sum X_a^2=\sum R_a^2=\Delta_{S^2}\),
\(\sum n_aX_a=0\), and \(\sum X_an_a=2\).
The six observables are
\begin{equation}
 O_{ij}=K_i\cdot K_j-J_i\cdot J_j\quad(1\le i<j\le3),
 \qquad
 O_{ii}=K_i^2-J_i^2-\mathbf1=\rho_i^2\mathbf1.
 \label{core:gram-operators}
\end{equation}
Set \(O_{ji}=O_{ij}\) when a full \(3\times3\) array is used.
The diagonal subtraction in \eqref{core:gram-operators} is retained
throughout.

\begin{proposition}[Common domain, null descent, and fixed-vector graph density]
\label{core:common-domain}
Every fixed finite word in the generators preserves
\(\mathcal D_{\mathrm{sm},c}\) and \(\mathcal D_{\mathrm{fin}}\);
the finite harmonic cutoff may increase.
Each \(O_{ij}\) commutes with the diagonal \(T_\rho(G)\), is symmetric
for \(\eta\), and preserves its null space.  It therefore defines a
densely defined symmetric operator on \(\mathcal H_\eta\).
The completion of \(\mathcal D_{\mathrm{fin}}/\ker\eta\) is the same
space \(\mathcal H_\eta\).

More precisely, for a fixed \(u\in\mathcal D_{\mathrm{sm},c}\), the tensor
harmonic projections
\begin{equation}
 P_L=\bigotimes_{i=1}^4\mathbf1_{\{j_i\le L\}}
 \label{core:harmonic-projection}
\end{equation}
satisfy \(P_Lu\to u\) in \(\eta\) and in the graph norm of every fixed
finite ordered Gram word.  No assertion of essential self-adjointness,
or of symmetry of noncommuting products, is included.
\end{proposition}

\begin{proof}
The coefficients in \eqref{core:generators} are polynomial in the
labels; there are no label derivatives or inverse label powers.
Thus support and flat boundary jets are preserved by every finite word.
Rotations preserve harmonic degree.  For a homogeneous harmonic
polynomial \(H_j\),
\[
 X_a(H_j|_{S^2})=(\partial_aH_j)|_{S^2}
                       -j n_a(H_j|_{S^2}),
\]
and multiplication by \(n_a\) has only degrees \(j-1,j+1\).
Hence a boost changes degree by at most one.  This proves the domain
claims; it is not a statement that a finite boost preserves finite
harmonic content.

Auxiliary symmetry of \(O_{ij}\) follows from
\eqref{core:generators}, since different legs commute.
The commutators in \eqref{core:casimir} show that the contracted
Lorentz bilinear form \(K_i\cdot K_j-J_i\cdot J_j\) commutes with all
diagonal Lie generators.  The group is connected, so it commutes with
its diagonal action on smooth functions.  For each fixed \(h\),
auxiliary integration by parts consequently gives
\[
 \langle O_{ij}u,T_\rho(h)v\rangle
   =\langle u,T_\rho(h)O_{ij}v\rangle .
\]
Every inserted test is smooth and bounded, and all label support lies
in a finite-measure box.  Proposition~\ref{core:eta-factorization}
justifies the absolute group and label integrations, yielding
\(\eta(O_{ij}u,v)=\eta(u,O_{ij}v)\).

If \(n\) is null, domain preservation makes \(O_{ij}^2n\) admissible.
Positivity and Cauchy--Schwarz for the semidefinite form give
\begin{equation}
 \eta(O_{ij}n,O_{ij}n)=\eta(n,O_{ij}^2n)=0.
 \label{core:null-descent}
\end{equation}
This is the required null descent; symmetry alone would not suffice
without the square insertion.  Composition then gives null descent
for every ordered finite Gram word.

Finally \(P_Lu\) preserves the exact label support and every flat
boundary jet.  Smoothness on the compact label box times \(Q\) implies
uniform convergence in each fixed angular \(C^m\) norm.  One way to see
this is to apply sufficiently high powers of
\(1-\sum_i\Delta_{S^2,i}\), whose norms are uniformly bounded on the
box, and then use the spectral tail estimate and Sobolev embedding.
Any fixed Gram word is a finite-order angular differential operator
with uniformly bounded coefficients on this box.  Thus its insertion
into \(u-P_Lu\) tends uniformly to zero.  The bound
\eqref{core:eta-bound}, integrated over the finite box, proves the
claimed \(\eta\) and graph convergence.  The quotient of
\(\mathcal D_{\mathrm{fin}}\) is consequently dense in the same
completion.
\end{proof}

\section{The full target set and the prescribed finite-harmonic family}
\label{core:family-section}

\subsection{Uniform geometry of the five-dimensional target set}

Let \(e=(1,1,1)^T\), and define
\begin{equation}
 A_0=\frac43 I_3-\frac13ee^T,\qquad
 \mathcal K=
 A_0+\{H=H^T:\operatorname{tr}H=0,\ \|H\|_F\le1/24\}.
 \label{core:target-set}
\end{equation}
This is a compact convex set with nonempty relative interior in the
five-dimensional trace-three affine space.  Fix
\begin{equation}
 \begin{gathered}
 C_0=\frac1{\sqrt3}
 \begin{pmatrix}1&1&-1\\1&-1&1\\1&-1&-1\end{pmatrix},
 \quad Q_0=C_0A_0^{-1/2}\in\mathrm{SO}(3),\quad
 C(A)=Q_0A^{1/2},\\
 c_i=C(A)e_i\quad(i\le3),\qquad c_4=-C(A)e,\qquad
 a_i=|c_i|,\qquad q_i=c_i/a_i .
 \end{gathered}
 \label{core:face-data}
\end{equation}
Here \(C_0^TC_0=A_0\) and \(\det C_0=4/(3\sqrt3)>0\).
These definitions give the exact identities
\begin{equation}
 \sum_{i=1}^4a_iq_i=0,\qquad
 a_i a_j q_i\cdot q_j=A_{ij}\ (i,j\le3),\qquad
 \sum_{i=1}^3a_i^2=3.
 \label{core:weighted-closure}
\end{equation}

Use the fixed base stereographic chart
\(z_i=(q_{i,x}+iq_{i,y})/(1-q_{i,z})\), and define
\begin{equation}
 \begin{split}
 \mu_A(z)&=\frac{(z-z_1)(z_2-z_3)}
                    {(z-z_3)(z_2-z_1)},\qquad
 \zeta_A=\mu_A(z_4),\\
 s_A(x)&=(q_1,q_2,q_3,\mu_A^{-1}(\zeta_A+x)),\qquad
 |x|<r_0=\frac1{64},\\
 \Phi_A(g,x)&=g\,s_A(x).
 \end{split}
 \label{core:moving-chart}
\end{equation}
The fourth component is interpreted as a sphere point, including when
its affine coordinate is infinite.  The symbol \(\Phi_A\) for this
coordinate map is distinct from the state \(\Phi_{N,A}\) defined below.

\begin{proposition}[Uniform chart, density, and finite mixed derivatives]
\label{core:geometry}
On all of \(\mathcal K\),
\begin{equation}
 \frac7{24}I_3\preceq A\preceq\frac{11}{8}I_3,\qquad
 a_-:=\sqrt{\frac78}\le a_i\le a_+:=\sqrt{\frac98}.
 \label{core:geometric-bounds}
\end{equation}
All four reference points are uniformly separated.  The maps
\(\Phi_A:G\times D_{r_0}\to Q\) are diffeomorphisms onto their open
images and depend smoothly on \(A\).

Fix any compact set \(\Gamma\subset G\).  On a common compact group
neighborhood of \(\Gamma\cup\{e\}\), the moving coordinates, their
inverses, and the coarea density
\begin{equation}
 dm=H_A(g,x)\,dg\,d^2x
 \label{core:moving-density-definition}
\end{equation}
have all prescribed finite mixed parameter and coordinate derivatives
uniformly bounded.  The functions \(H_A\) are bounded above and away
from zero there, and the same derivative conclusion holds for
\(H_A^{1/2}\), \(H_A^{-1/2}\), and
\(\log\delta(g,s_{A,i}(x))\).
The supports
\(\{\Phi_A(g,x):g\in\Gamma,\ |x|\le r_0/2\}\) have a common positive
collar inside the respective moving coordinate images.
\end{proposition}

\begin{proof}
The eigenvalues of \(A_0\) are \(1/3,4/3,4/3\), and
\(\|H\|_{\mathrm{op}}\le1/24\).  This proves the matrix bounds.
For \(i\le3\), \(23/24\le a_i^2=A_{ii}\le25/24\), while
\(a_4^2=e^TAe\in[7/8,9/8]\).  If \(m=7/24\), then
\[
 \begin{split}
 |q_i-q_j|^2
 &=|C(e_i/a_i-e_j/a_j)|^2
 \ge m(a_i^{-2}+a_j^{-2})\ge\frac{14}{27}
       \quad(i\ne j\le3),\\
 |q_i-q_4|^2
 &=|C(e_i/a_i+e/a_4)|^2
 \ge\frac{6m}{a_+^2}=\frac{14}{9}.
 \end{split}
\]
Thus \(d_0=\sqrt{14/27}\) is a common separation.  Also
\(\det[q_1\ q_2\ q_3]\ge m^{3/2}/a_+^3>0\).

We justify smooth uniform parameter dependence before using compactness.
The derivative of \(A^{1/2}\) in direction \(E\) solves
\(A^{1/2}X+XA^{1/2}=E\), with solution
\[
 X=\int_0^\infty e^{-tA^{1/2}}Ee^{-tA^{1/2}}\,dt .
\]
Its norm is at most \(\|E\|/(2\sqrt m)\).  Each higher derivative solves
the same Sylvester equation with a finite sum of lower derivatives on
the right.  Induction gives every prescribed finite derivative on a
neighborhood of \(\mathcal K\); the positive bounds for \(a_i\) then
give the corresponding assertion for \(a_i,q_i\).

The original base stereographic pole stays separated.  Indeed, if
\(S=A^{1/2}\), \(S_0=A_0^{1/2}\), then
\(S(S-S_0)+(S-S_0)S_0=A-A_0\), so
\[
 \|C(A)-C_0\|_{\mathrm{op}}
 \le\frac{1/24}{\sqrt{7/24}+\sqrt{1/3}}<\frac1{24}.
\]
For a unit vector \(v\), \(|u/|u|-v|\le2|u-v|\).
The first three directions therefore move by less than \(1/12\) and
the fourth by less than \(\sqrt3/12\).  Consequently
\begin{equation}
 |q_{i,z}|\le\frac{5\sqrt3}{12}<\frac34,\qquad
 |z_i|\le\sqrt7,\qquad
 |z_i-z_j|\ge d_z:=\sqrt{\frac7{54}}.
 \label{core:stereographic-bounds}
\end{equation}
The last inequality follows from the spherical chord formula.
Cross-ratio moduli are ratios of chord products, hence
\[
 \frac7{54}\le|\zeta_A|\le\frac{54}{7},\qquad
 |\zeta_A-1|\ge\frac7{54}.
\]
For \(w=\zeta_A+x\), \(|x|\le r_0\), this implies
\begin{equation}
 |w|<8,\qquad |w|,\ |w-1|\ge
 \epsilon_*:=\frac7{54}-\frac1{64}=\frac{197}{1728}.
 \label{core:cross-ratio-bounds}
\end{equation}

A projective inverse, valid also at an affine pole, is furnished by
\begin{equation}
 U_A=
 \begin{pmatrix}
 z_3(z_2-z_1)&-z_1(z_2-z_3)\\
 z_2-z_1&-(z_2-z_3)
 \end{pmatrix},
 \qquad
 |\det U_A|\ge d_z^3,\quad
 \|U_A\|_F\le M_U:=8\sqrt7 .
 \label{core:projective-inverse}
\end{equation}
Its least singular value is at least \(s_U=d_z^3/M_U\).
Writing
\[
 P(v)=
 \frac{(2\operatorname{Re}(v_1\overline v_2),
         2\operatorname{Im}(v_1\overline v_2),
         |v_1|^2-|v_2|^2)}
      {|v_1|^2+|v_2|^2},
\]
the fourth sphere point is \(P(U_A(w,1)^T)\), whose denominator is
at least \(s_U^2\).  Every prescribed finite mixed \(A,x\) derivative
is therefore bounded.  In addition,
\[
 |P(U_Au)-P(U_Av)|
   =\frac{2|\det U_A|\,|\det(u,v)|}
          {\|U_Au\|\,\|U_Av\|}.
\]
Using the three reference vectors \((0,1),(1,1),(1,0)\) and
\(\|(w,1)\|\le\sqrt{65}\), all moving-slice pair distances are at least
\begin{equation}
 d_*=\min\left\{d_0,
 \frac{2d_z^3\epsilon_*}{M_U^2\sqrt{130}}\right\}>0.
 \label{core:slice-separation}
\end{equation}

The first three images under \(\Phi_A\) determine \(g\) uniquely, and
their cross ratio with the fourth determines \(x\); thus the map is
injective.  Its differential is invertible: a Möbius infinitesimal
field vanishing at three distinct points is zero, since its affine
expression has degree at most two.  The remaining two real slice
directions move the fourth point independently.  This proves local
invertibility and hence the asserted diffeomorphism onto the image.

Choose relatively compact group neighborhoods \(G_1,G_2\) with
\(\Gamma\cup\{e\}\subset G_1\) and \(\overline G_1\subset G_2\).
There are constants \(0<m_\delta\le M_\delta<\infty\) bounding
\(\delta\) on \(\overline G_2\times S^2\).
The chord transformation law
\[
 |gq-gq'|=\frac{|q-q'|}
                 {\sqrt{\delta(g,q)\delta(g,q')}}
\]
then gives separation at least \(d_*/M_\delta\) in the compact orbit
image.  Equivalently, the vertical differential of the joint map
\((A,g,x)\mapsto(A,\Phi_A(g,x))\) is invertible on this compact set.
Its inverse matrix is uniformly bounded, and differentiating the
inverse relation proves every prescribed finite bound on the inverse
jets.  A fixed finite group atlas and a fixed finite sphere atlas
suffice; no single affine chart is asserted to contain the orbit image.

Here is a positive density formula, which also makes the density
bounds explicit.  Put
\(\Delta_A=(z_2-z_1)(z_3-z_1)(z_3-z_2)\).
At the identity, in Lie coordinates with infinitesimal Möbius field
\(\alpha+\beta z+\gamma z^2\), the Haar density is
\((4\pi^4)^{-1}d^2\alpha\,d^2\beta\,d^2\gamma\).
The first-three-point complex Jacobian is the Vandermonde
\(\Delta_A\); the remaining complex block is
\((\mu_A^{-1})'(w)\).  Since \(|\det U_A|=|\Delta_A|\),
\begin{equation}
 \begin{split}
 H_A(e,x)&=
 \frac{4|\Delta_A|^4}
 {\displaystyle\prod_{i=1}^3(1+|z_i|^2)^2
       \|U_A(\zeta_A+x,1)^T\|^4},\\
 H_A(g,x)&=H_A(e,x)
            \prod_{i=1}^4\delta(g,s_{A,i}(x))^{-2}.
 \end{split}
 \label{core:combined-density}
\end{equation}
The second identity is the area law and left Haar invariance.
The formula remains smooth at an affine pole.  For example, at the
identity it is bounded below and above by the positive constants
\[
 c_-=\frac{4d_z^{12}}{8^6M_U^4\,65^2},\qquad
 c_+=\frac{4(2\sqrt7)^{12}M_U^4}{d_z^{12}},
\]
and throughout the compact product it lies between
\(c_-M_\delta^{-8}\) and \(c_+m_\delta^{-8}\).
All denominators are separated from zero.  The already established
finite derivative bounds therefore prove the assertions for
\(H_A^{\pm1/2}\) and \(\log\delta\).

Finally the set
\[
 \{(A,\Phi_A(g,x)):A\in\mathcal K,\ g\in\Gamma,\ |x|\le r_0/2\}
\]
is compactly contained in the joint moving-chart image obtained with
\(A\) in a small open neighborhood of \(\mathcal K\), \(g\in G_1\),
and \(|x|<r_0\).  Its distance from the complement is positive in a
fixed product background metric.  This proves the common collar,
including smooth zero extension across the moving chart boundaries.
\end{proof}

\subsection{The fixed profiles and exactly one harmonic cutoff}

Fix, once and independently of \(A,N\), profiles
\begin{equation}
 \begin{gathered}
 a_G\in C_c^\infty(G),\quad \int_Ga_G\,dg=1,\qquad
 b\in C_c^\infty(D_1),\quad \|b\|_{L^2(\mathbb R^2)}=1,\\
 \beta\in C_c^\infty((-1/4,1/4)),\quad
 \|\beta\|_{L^2(\mathbb R)}=1 .
 \end{gathered}
 \label{core:fixed-profiles}
\end{equation}
No symmetry or centering condition on these profiles is imposed.
Set \(b_N(x)=\sqrt N\,b(\sqrt N x)\), and write
\(\rho_i=Na_i(A)+r_i\) on the packet.  Define
\begin{equation}
 F_{N,A}(\rho)=
 \prod_{i=1}^4\frac{\beta(\rho_i-Na_i(A))}{2\rho_i},
 \qquad |r_i|<\frac14 .
 \label{core:packet}
\end{equation}
The expression is extended by zero away from its support.
For \(N\ge1\), \(\rho_i\ge Na_- -1/4>0\) there.

Use the actual combined coarea density of
\eqref{core:moving-density-definition}, and put
\begin{equation}
 \begin{split}
 \theta_{A,\rho}(g,x)&=\sum_i\rho_i\log\delta(g,s_{A,i}(x)),\\
 u^\infty_{N,A,\rho}(\Phi_A(g,x))
 &=H_A(g,x)^{-1/2}e^{-i\theta_{A,\rho}(g,x)}
                          a_G(g)b_N(x),\\
 \Phi_{N,A}&=F_{N,A}u^\infty_{N,A},\\
 v_{N,A}&=F_{N,A}P_{N^3}u^\infty_{N,A}.
 \end{split}
 \label{core:state-definition}
\end{equation}
The angular lift is extended by zero outside the moving chart.
For \(N\ge N_{\mathrm{supp}}:=2^{14}\), its shape support lies in
\(|x|\le r_0/2\).  Proposition~\ref{core:geometry} then proves joint
smoothness of this zero extension.  This uses the original profiles,
without inserting a further cutoff.

For clarity, the use of \(H_A\) does not change the state under a
different quotient density convention.  If
\(dm=J_A(g,x)\,dg\,w_A(x)d^2x\), the same state satisfies
\(W_{A,\rho}u^\infty=a_Gb_N/\sqrt{w_A}\).
The identification
\(\widehat W_{A,\rho}=\sqrt{w_A}W_{A,\rho}\) is precisely
\begin{equation}
 \widehat W_{A,\rho}u=\sqrt{H_A}\,e^{i\theta_{A,\rho}}u\circ\Phi_A,
 \qquad
 \widehat I_{A,\rho}u=\int_G\widehat W_{A,\rho}u\,dg.
 \label{core:flat-moving-transform}
\end{equation}
It has flat quotient measure \(d^2x\).  In particular
\begin{equation}
 \widehat I_{A,\rho}u^\infty_{N,A,\rho}=b_N,\qquad
 d\Pi(\rho)|F_{N,A}(\rho)|^2
       =\prod_i|\beta(r_i)|^2\,d^4r,\qquad
 \|\Phi_{N,A}\|_\eta=1.
 \label{core:packet-normalization}
\end{equation}
Only the product density \(H_A\) enters the uniform estimates.

The intermediate \(\Phi_{N,A}\) belongs to
\(\mathcal D_{\mathrm{sm},c}\).  The prescribed vector is exactly
\begin{equation}
 v_{N,A}\in\mathcal D_{R_N,N^3},\qquad
 R_N=Na_++\frac14.
 \label{core:finite-admissibility}
\end{equation}
For each fixed \(N\), these states depend smoothly on \(A\), including
in the \(\eta\) graph norm of any fixed finite Gram word: they extend
smoothly to a neighborhood of \(\mathcal K\), with a common finite
label box, and Proposition~\ref{core:eta-factorization} applies to
their derivatives.  Uniform derivative estimates as \(N\) varies
require the quantitative arguments given below and in the later
mean-map section.

\begin{theorem}[Uniform approximation by the prescribed six-Gram family]
\label{core:uniform-theorem}
With the measures, domains, target set, and fixed profiles defined in
\eqref{core:sphere-measure}--\eqref{core:finite-admissibility}, there
exist finite constants \(C,N_0\), independent of \(A\in\mathcal K\),
the integer \(N\ge N_0\), and the six index pairs, such that
\([v_{N,A}]\ne0\) in \(\mathcal H_\eta\) and
\begin{equation}
 \psi_{N,A}=\frac{[v_{N,A}]}{\|v_{N,A}\|_\eta},\qquad
 \max_{1\le i\le j\le3}
 \bigl\|(O_{ij}-N^2A_{ij})\psi_{N,A}\bigr\|_\eta
       \le C N^{3/2}.
 \label{core:uniform-residual}
\end{equation}
Every ordered finite Gram word is defined on these vectors.
The projector in the definition of \(v_{N,A}\) is applied once, to the
angular state, before any Gram insertion.
\end{theorem}

The theorem concerns the specified quotient and the unaltered family.
The following proof supplies its geometric and analytic hypotheses;
they are not additional assumptions.  In particular, no commutation
of \(P_{N^3}\) with a Gram, and no replacement of a Gram by \(POP\), will
be used.

\section{Compact-orbit reduction and the exact principal center}
\label{core:reduction-section}

\subsection{An actual compact-orbit reduction}

For fixed \(A,\rho\), conjugate an original Gram by the moving transform:
\(\widehat O_{ij}=\widehat W_{A,\rho}O_{ij}
\widehat W_{A,\rho}^{-1}\).
The cocycle and \eqref{core:combined-density} give
\(\widehat W_{A,\rho}T_\rho(h)=L_h\widehat W_{A,\rho}\).
Thus \(\widehat O_{ij}\) commutes with left translations in \(g\).

\begin{lemma}[Horizontal reduction with the original filtration]
\label{core:horizontal-reduction}
There are differential operators \(D^{\mathrm{hor}}_{ij,A,\rho}\) on the
shape disk such that, for smooth tests with compact orbit support,
\begin{equation}
 \widehat I_{A,\rho}(O_{ij}u)
   =D^{\mathrm{hor}}_{ij,A,\rho}\widehat I_{A,\rho}u .
 \label{core:horizontal-identity}
\end{equation}
Giving a derivative and a label factor each degree one, these operators
have total degree at most two.  After the exact substitution
\(\rho=Na(A)+r\), \(|r_i|\le1/4\), they take the form
\begin{equation}
 D^{\mathrm{hor}}_{ij,A,Na+r}
 =N^2V_{ij}(A,x)
       +N L^{(1)}_{ij}(A,r,x,\partial_x)
       +L^{(2)}_{ij}(A,r,x,\partial_x),
 \qquad \operatorname{ord}L^{(k)}_{ij}\le k.
 \label{core:horizontal-filtration}
\end{equation}
Every prescribed finite mixed \(A,r,x\) derivative of their coefficients
has a uniform bound on the closed shape disk and all of \(\mathcal K\).
\end{lemma}

\begin{proof}
Each \(J\) in \eqref{core:generators} has angular order one and label
degree zero.  Each \(K\) has angular order one plus multiplication of
label degree at most one.  Each Gram consequently has total filtered
degree at most two.  A label-independent coordinate change and
conjugation by \(H_A^{1/2}\) preserve that filtration.
Conjugation by \(e^{i\theta_{A,\rho}}\) does so as well, since a derivative
of \(\theta\) is linear in \(\rho\).

Choose a fixed ordered basis \(Y_1,\ldots,Y_6\) of left-invariant group
fields, whose flows are right multiplication.  Using the ordered
monomials \(Y_1^{\beta_1}\cdots Y_6^{\beta_6}\), write
\begin{equation}
 \widehat O_{ij}=
 \sum_{|p|+|\alpha|+|\beta|\le2}
 c_{ij,p\alpha\beta}(A,x)\,
       \rho^p\partial_x^\alpha Y^\beta .
 \label{core:ordered-horizontal}
\end{equation}
The coefficients are independent of \(g\), because the operator
commutes with all left translations.  This follows first for its
principal symbol, expressed in the invariant frame, and then
inductively for the lower orders; commutators from ordering are
absorbed into those lower orders.  The coefficient bounds can
therefore be checked at \(g=e\), where
Proposition~\ref{core:geometry} supplies all finite mixed derivatives.

Unimodularity implies \(\int_GY_jF\,dg=0\) for
\(F\in C_c^\infty(G)\).  Iterating this identity kills every nonempty
ordered group word in \eqref{core:ordered-horizontal}.  Shape
derivatives pass through the compact orbit integral.  Consequently
\[
 D^{\mathrm{hor}}_{ij,A,\rho}
   =\sum_{|p|+|\alpha|\le2}
       c_{ij,p\alpha0}(A,x)\rho^p\partial_x^\alpha,
\]
which proves \eqref{core:horizontal-identity}.  In particular all
derivatives of the compact group profile integrate to zero.
Substituting \(\rho=Na+r\), the filtration forces the \(N^2\) term to
have differential order zero and the \(N\) term to have order at most
one.  Smoothness of \(a(A)\) gives the asserted uniform coefficient
bounds in \eqref{core:horizontal-filtration}.
\end{proof}

\subsection{Identification with the two-branch Ward expression}

We give an explicit local identification, so that horizontal reduction
does not require a separate Ward assumption.  Put
\begin{equation}
 h_i=\frac{1-i\rho_i}{2},\qquad D_i=1+|z_i|^2,\qquad
 \varphi(z)=\prod_iD_i^{-2h_i}u(z).
 \label{core:ward-weights}
\end{equation}
For one leg and
\(g^{-1}=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
the planar action is
\[
 \varphi(z)\longmapsto
 |cz+d|^{-4h}\varphi\!\left(\frac{az+b}{cz+d}\right).
\]
If \(p(z)\) is a forward infinitesimal Möbius polynomial, its derivative
is
\begin{equation}
 d\pi(p)=-p(z)\partial_z-\overline{p(z)}\partial_{\bar z}
                  -h p'(z)-h\overline{p'(z)}.
 \label{core:equal-weights}
\end{equation}
Both branches have weight \(h\).  Complex conjugation here applies to
the geometric coefficients, not to \(h\); for \(p(z)=z\), the constant
term is \(-2h=-1+i\rho\).

For \(i\ne j\), direct contraction of the original generators in this
gauge gives a holomorphic and an antiholomorphic copy of
\begin{equation}
 \mathscr O^{(z)}_{ij}
 =(z_i-z_j)^2\partial_i\partial_j
 -2h_j(z_i-z_j)\partial_i
 +2h_i(z_i-z_j)\partial_j-2h_ih_j.
 \label{core:ward-pair-operator}
\end{equation}
One direct derivation uses
\(v(z)=((1-z^2)/2,\ i(1+z^2)/2,\ z)\) and
\(L_a=v_a\partial_z+h v_a'\).
The Gram contraction is
\(-2\sum_a(L_{ia}L_{ja}+\overline L_{ia}\overline L_{ja})\),
where the barred operator keeps the same \(h_i\).
The identity
\(\sum_av_a(z_i)v_a(z_j)=-\tfrac12(z_i-z_j)^2\)
and its derivatives give all four terms of
\eqref{core:ward-pair-operator}.  This also fixes its normalization.

Let \(w\) be the cross ratio in \eqref{core:moving-chart}, and define
\begin{equation}
 \begin{split}
 &(t_{12},t_{13},t_{14},t_{23},t_{24},t_{34})\\
 &\quad=(-2h_1,0,0,\,
 h_1-h_2-h_3+h_4,\,
 h_1-h_2+h_3-h_4,\,
 -h_1+h_2-h_3-h_4),\\
 P_{\mathrm{flat}}(z)&=\prod_{i<j}|z_i-z_j|^{2t_{ij}},\qquad
 \mathcal P(z)=\prod_iD_i^{2h_i}P_{\mathrm{flat}}(z).
 \end{split}
 \label{core:ward-section}
\end{equation}
The powers of positive distances use their real logarithms.
Each row sum is \(\sum_{j\ne i}t_{ij}=-2h_i\).
The two Möbius transformation identities for \(D_i\) and \(z_i-z_j\)
therefore imply
\[
 \mathcal P(gz)=\mathcal P(z)
                    \prod_i\delta(g,z_i)^{1-i\rho_i}.
\]
Hence \(\mathcal P F(w,\bar w)\) is a local formal invariant section
for \eqref{core:action}.

Define \(D^{\mathrm{Ward}}_{ij}\) by the local differential identity
\begin{equation}
 O_{ij}(\mathcal P F)=\mathcal P D^{\mathrm{Ward}}_{ij}F.
 \label{core:ward-definition}
\end{equation}
This definition is explicit through
\eqref{core:ward-pair-operator}: conjugate its holomorphic and
antiholomorphic copies by \(P_{\mathrm{flat}}\), then apply them to
\(F(w,\bar w)\).  For example, if
\[
 \ell_i=\partial_i\log P_{\mathrm{flat}}
           =\sum_{k\ne i}\frac{t_{ik}}{z_i-z_k},\qquad
 w_i=\partial_i w,\qquad w_{ij}=\partial_i\partial_jw,\qquad z_{ij}=z_i-z_j,
\]
the holomorphic coefficients of
\(d_{ij}\partial_w^2+b_{ij}\partial_w+c_{ij}\) are exactly
\begin{equation}
 \begin{split}
 d_{ij}&=z_{ij}^2w_iw_j,\\
 b_{ij}&=z_{ij}^2(w_{ij}+\ell_iw_j+\ell_jw_i)
                          -2h_jz_{ij}w_i+2h_iz_{ij}w_j,\\
 c_{ij}&=z_{ij}^2(\ell_i\ell_j+t_{ij}/z_{ij}^2)
                          -2h_jz_{ij}\ell_i+2h_iz_{ij}\ell_j-2h_ih_j.
 \end{split}
 \label{core:ward-coefficients}
\end{equation}
The other branch replaces the geometric variables by their conjugates
and again retains the same weights.  Invariance makes the coefficients
functions of \(w,\bar w\); the formula can be evaluated in any local
projective frame.

On a finite sphere chart where \(\mathcal P\) is defined, set
\begin{equation}
 S_{A,\rho}(x)=
    H_A(e,x)^{1/2}\mathcal P(s_A(x)).
 \label{core:ward-multiplier}
\end{equation}
It is smooth and nonvanishing locally.  The density and phase
transformation laws give the pointwise identity
\[
 \widehat W_{A,\rho}(\mathcal P F)(g,x)
       =S_{A,\rho}(x)F(\zeta_A+x,\overline{\zeta_A+x}),
\]
independent of \(g\).
Apply the local conjugated differential expression
\eqref{core:ordered-horizontal} to this group-constant function.
The nonempty group words vanish pointwise; comparing with
\eqref{core:ward-definition} yields
\begin{equation}
 D^{\mathrm{hor}}_{ij,A,\rho}
     =S_{A,\rho}D^{\mathrm{Ward}}_{ij}S_{A,\rho}^{-1},
 \label{core:ward-identification}
\end{equation}
with the translation \(w=\zeta_A+x\) understood.
This is an identity of local differential expressions.  The formal
section was not integrated or admitted to a Hilbert space; the actual
integration identity on compact-orbit tests was already proved in
Lemma~\ref{core:horizontal-reduction}.  Projective sphere charts handle
an affine pole, and the compact differential expression extends there.
For estimates we use \(H_A\), not separate bounds on a choice of
\(S_{A,\rho}\) or on a split quotient density.

\subsection{Weighted closure gives the exact center}

\begin{lemma}[Principal-center identity]
\label{core:center}
The leading coefficient in
\eqref{core:horizontal-filtration} satisfies
\begin{equation}
 V_{ij}(A,0)=A_{ij},\qquad
 |V_{ij}(A,x)-A_{ij}|\le C_{\mathrm{cen}}|x|
 \quad(A\in\mathcal K,\ |x|\le r_0)
 \label{core:principal-center}
\end{equation}
for all six index pairs, with one constant \(C_{\mathrm{cen}}\).
\end{lemma}

\begin{proof}
Let \(q_A=s_A(0)\).  On the moving physical coordinate image define
\[
 \Theta_A(\Phi_A(g,x))
       =\sum_{i=1}^4 a_i(A)\log\delta(g,s_{A,i}(x)).
\]
At \(g=e\) this function is zero for every \(x\), so its two shape
derivatives vanish.  Its rotational derivatives vanish because
\(\delta(k,n)=1\) for rotations.  For a forward boost in direction \(b\),
\[
 \left.\frac{d}{dt}
 \Theta_A(\exp(tB_b)q_A)\right|_{t=0}
       =b\cdot\sum_i a_iq_i=0
\]
by \eqref{core:weighted-closure}.  The six orbit directions and two
shape directions form a basis of \(T_{q_A}Q\), by
Proposition~\ref{core:geometry}.  Thus
\begin{equation}
 d_q\Theta_A(q_A)=0 .
 \label{core:phase-stationarity}
\end{equation}
The parameter \(A\) is held fixed in this physical derivative.

The actual inverse transform has phase \(e^{-iN\Theta_A}\), and
\[
 e^{iN\Theta_A}(-iX)e^{-iN\Theta_A}
       =-iX-N(X\Theta_A).
\]
By \eqref{core:generators}, the order-\(N\) multiplier in a transformed
boost on leg \(i\) is \(a_iq_i-X_i\Theta_A\), and that in a transformed
rotation is \(-R_i\Theta_A\).
At \(q_A\), equation~\eqref{core:phase-stationarity} makes these
\(a_iq_i\) and zero, respectively.
Consequently the derivative-free order-\(N^2\) term of the original
off-diagonal Gram is
\(a_i a_jq_i\cdot q_j=A_{ij}\).
Derivatives of an order-\(N\) phase coefficient contribute only order
\(N\).  Coordinate reordering and density conjugation cannot add
order-\(N^2\) terms from the other filtered pieces.
The group-independent, derivative-free coefficient retained by
horizontal reduction is therefore exactly this value.
For the diagonal, \(O_{ii}=\rho_i^2\) gives
\(V_{ii}=a_i^2=A_{ii}\) directly.

The uniform first \(x\)-derivative bounds from
Lemma~\ref{core:horizontal-reduction} now give the second assertion by
the mean-value estimate on the disk.
\end{proof}

\begin{lemma}[Residual of the genuine smooth intermediate]
\label{core:smooth-residual}
There is \(C_{\mathrm{sm}}<\infty\), independent of \(A,N\) and the six
pairs, such that for \(N\ge2^{14}\),
\begin{equation}
 \max_{i\le j\le3}
 \|(O_{ij}-N^2A_{ij})\Phi_{N,A}\|_\eta
                  \le C_{\mathrm{sm}}N^{3/2}.
 \label{core:smooth-residual-equation}
\end{equation}
\end{lemma}

\begin{proof}
In two shape dimensions the fixed bump has the exact scaling laws
\begin{equation}
 \|b_N\|_2=1,\qquad
 \|\partial^\alpha b_N\|_2
       =N^{|\alpha|/2}\|\partial^\alpha b\|_2,\qquad
 \||x|b_N\|_2=N^{-1/2}\||x|b\|_2.
 \label{core:bump-scaling}
\end{equation}
The \(N^2(V_{ij}-A_{ij})\) contribution in
\eqref{core:horizontal-filtration} is therefore \(O(N^{3/2})\).
The term \(NL^{(1)}_{ij}b_N\) is
\(O(N^{3/2}+N)\), and \(L^{(2)}_{ij}b_N\) is
\(O(N+\sqrt N+1)\).  All constants are uniform in \(A,r\).
Use \eqref{core:horizontal-identity},
\eqref{core:packet-normalization}, and the positive factorization to
obtain the fixed-label residual bound.  Integration against
\(d\Pi|F_{N,A}|^2\), whose total mass is one, gives
\eqref{core:smooth-residual-equation}.
For a diagonal one may also use directly
\(\rho_i^2-N^2A_{ii}=2Na_ir_i+r_i^2=O(N)\).
\end{proof}

\section{The single harmonic cutoff and completion of the proof}
\label{core:cutoff-section}

Give \(Q\) its product round metric.  The Sobolev norm \(H^s(Q)\) is
defined by the spectral power of
\(1-\sum_{i=1}^4\Delta_{S^2,i}\); its integer norms are equivalent to
the usual finite sums of covariant-derivative \(L^2\) norms.

\begin{lemma}[Tenth-order bound for the actual moving lift]
\label{core:h10}
For the profiles and lift in \eqref{core:state-definition}, there is a
constant \(C_{10}\) such that
\begin{equation}
 \sup_{\substack{A\in\mathcal K\\
                  \rho\in\operatorname{supp}F_{N,A}}}
 \|u^\infty_{N,A,\rho}\|_{H^{10}(Q)}
                  \le C_{10}N^{10}\qquad(N\ge2^{14}).
 \label{core:h10-equation}
\end{equation}
\end{lemma}

\begin{proof}
On the common compact collar,
\(\rho=Na(A)+r\), \(|r_i|\le1/4\), implies \(|\rho|\le CN\).
Every fixed positive derivative of the phase is therefore \(O(N)\).
Apply an angular differential word of order \(k\le10\) to the actual
formula \eqref{core:state-definition}.  The chain and product rules
give a finite sum of terms consisting of a uniformly bounded smooth
coefficient, a factor \(N^p\), a fixed derivative of \(a_G\), and
\(\partial_x^\alpha b_N\), with \(p+|\alpha|\le k\).
The phase has modulus one, and the remaining density, chart, and
inverse-chart derivatives are bounded by
Proposition~\ref{core:geometry}.  Integration in the compact group
coordinate and \eqref{core:bump-scaling} bound each term in \(L^2(Q)\)
by
\[
 C N^{p+|\alpha|/2}\le C N^k.
\]
Equivalently, the amplitude \(N^{1/2}\) is supported in shape volume
\(O(N^{-1})\), so no extra half power remains in the \(L^2\) norm.
The fixed smooth supports and the common collar justify the same
calculation after zero extension.  Summing the finitely many
derivative norms proves \eqref{core:h10-equation}.
\end{proof}

\begin{lemma}[One-cutoff state and Gram tails]
\label{core:tail}
For any fixed \(0<\varepsilon<1\) and \(k=0,1,2\),
\begin{equation}
 \sup_{\substack{A\in\mathcal K\\
                  \rho\in\operatorname{supp}F_{N,A}}}
 \|(1-P_{N^3})u^\infty_{N,A,\rho}\|_{C^k(Q)}
       \le C_{k,\varepsilon}N^{3k-8+\varepsilon}.
 \label{core:angular-tail}
\end{equation}
In particular, on fixing \(\varepsilon=1/2\), there are common constants
\(E,G,T<\infty\) such that, for
\(e_{N,A}=v_{N,A}-\Phi_{N,A}\),
\begin{equation}
 \begin{split}
 \|e_{N,A}\|_\eta&\le E N^{-15/2},\\
 \|O_{ij}e_{N,A}\|_\eta&\le G N^{-3/2},\\
 \|(O_{ij}-N^2A_{ij})e_{N,A}\|_\eta&\le T N^{-3/2}.
 \end{split}
 \label{core:graph-tail}
\end{equation}
For general fixed \(\varepsilon\), the last two rates are
\(O_\varepsilon(N^{-2+\varepsilon})\).
\end{lemma}

\begin{proof}
The real dimension of \(Q\) is eight.  Use the strict Sobolev embedding
\(H^s(Q)\hookrightarrow C^k(Q)\) with
\(s=k+4+\varepsilon/3\).
On the complement of \(P_{N^3}\), at least one harmonic degree is
\(N^3+1\) or larger, so the total Laplace eigenvalue is at least
\((N^3+1)(N^3+2)\).  The spectral norm estimate and
Lemma~\ref{core:h10} give
\[
 \begin{split}
 \|(1-P_{N^3})u^\infty\|_{C^k}
 &\le C
 [1+(N^3+1)(N^3+2)]^{(s-10)/2}\|u^\infty\|_{H^{10}}\\
 &\le C N^{3s-20}=C N^{3k-8+\varepsilon}.
 \end{split}
\]
The strict inequality \(s>k+4\) is essential; no endpoint
\(\varepsilon=0\) assertion is being made.

The original generator filtration gives, on the packet,
\begin{equation}
 \|O_{ij}h\|_{C^0(Q)}
 \le C_O\bigl(N^2\|h\|_{C^0}
                     +N\|h\|_{C^1}+\|h\|_{C^2}\bigr).
 \label{core:gram-filtration-bound}
\end{equation}
Indeed its second angular order has label degree zero, its first
angular order has label degree at most one, and its zeroth order has
label degree at most two.  There are only six operators and
\(|\rho|\le CN\), so a common constant suffices.

Let \(h=(P_{N^3}-1)u^\infty\), so \(e=F_{N,A}h\).
The Grams have no label derivatives and therefore commute with
multiplication by \(F_{N,A}\).  The absolute \(\eta\) bound and the
unit mass of \(d\Pi|F|^2\) convert each uniform \(C^0\) estimate to the
corresponding \(\eta\) estimate.  With \(\varepsilon=1/2\), the three
angular tails have powers \(N^{-15/2},N^{-9/2},N^{-3/2}\).
In \eqref{core:gram-filtration-bound} their contributions are
\(N^{-11/2},N^{-7/2},N^{-3/2}\), respectively.
This proves the first two bounds in \eqref{core:graph-tail}.
Since \(\sup_{\mathcal K}|A_{ij}|<\infty\), subtracting
\(N^2A_{ij}e\) gives the third.  The same computation with general
\(\varepsilon\) gives the stated rates.

This estimates \(O_{ij}(1-P_{N^3})u^\infty\) directly.  No commutator
with \(P_{N^3}\) has been discarded, and horizontal reduction has only
been applied to the genuine compact-orbit intermediate, whose support
is controlled.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{core:uniform-theorem}]
By \eqref{core:packet-normalization} and \eqref{core:graph-tail},
\[
 \|v_{N,A}\|_\eta\ge1-E N^{-15/2}.
\]
Take one integer
\begin{equation}
 N_0\ge
 \max\left\{2^{14},\left\lceil(2E)^{2/15}\right\rceil\right\}.
 \label{core:common-onset}
\end{equation}
Then the norm is at least \(1/2\), simultaneously for all
\(A\in\mathcal K\) and all integers \(N\ge N_0\).  In particular the
quotient class is nonzero.  The smooth residual and centered graph
tail give
\begin{equation}
 \|(O_{ij}-N^2A_{ij})v_{N,A}\|_\eta
       \le C_{\mathrm{sm}}N^{3/2}+T N^{-3/2}.
 \label{core:before-normalization}
\end{equation}
After division by the lower norm bound,
\[
 \|(O_{ij}-N^2A_{ij})\psi_{N,A}\|_\eta
 \le\frac{C_{\mathrm{sm}}N^{3/2}+T N^{-3/2}}
           {1-E N^{-15/2}}
 \le2(C_{\mathrm{sm}}+T)N^{3/2}.
\]
Taking \(C=2(C_{\mathrm{sm}}+T)\) proves the uniform conclusion for all
six pairs.  The finite-domain assertion follows from
\eqref{core:finite-admissibility} and
Proposition~\ref{core:common-domain}.
\end{proof}

\begin{remark}[Scope of the uniform theorem]
The constants depend on the once-fixed profiles and the displayed
model conventions.  Their finiteness and a common onset are proved;
a numerically sharp onset is not required.  The theorem is an
approximate simultaneous-eigenvector statement in a Hilbert quotient,
not a claim that the six operators commute or possess a joint spectral
measure.  It requires neither essential self-adjointness of their
minimal realizations nor an additional scalar-channel constraint.
The full-spin native comparison below is a separate unitary
identification of this same quotient and its common test action.
\end{remark}

% END core_proof.tex

% BEGIN consequences.tex
\section{Numerical geometry and fluctuation bounds}\label{cons:section}

Throughout this section the state is the actual normalized vector
$\psi_{N,A}$ of Theorem~\ref{core:uniform-theorem}, with its single angular
cutoff. All statements are uniform for $A\in\mathcal K$. Matrix norms without
a subscript are operator norms; $\|\cdot\|_F$ is the Frobenius norm. The
operators act on the common quotient domain established above. In particular,
the following expectations do not presume joint diagonalizability of the
six Gram operators.

\subsection{Positive mean matrices and relative fluctuations}

Set $O_{ji}=O_{ij}$ and define the real symmetric numerical matrices
\begin{equation}\label{cons:mean-definition}
 M_{N,ij}(A)=\eta(\psi_{N,A},O_{ij}\psi_{N,A}),\qquad
 S_N(A)=\frac{\operatorname{tr}M_N(A)}{3},\qquad
 B_N(A)=\frac{M_N(A)}{S_N(A)}.
\end{equation}
The word ``numerical'' distinguishes $M_N$ and its matrix functions from
operator-valued matrices. We use the convention that $\eta$ is antilinear in
its first argument. Symmetry of $O_{ij}$ makes every entry in
\eqref{cons:mean-definition} real.

\begin{corollary}[Mean geometry and relative fluctuations]\label{cons:means}
There is a common $N_1$ such that, for all integers $N\ge N_1$ and every
$A\in\mathcal K$,
\begin{align}
 \|M_N-N^2A\|&\le 3CN^{3/2},&
 \lambda_{\min}(M_N)&\ge \frac{7}{48}N^2,\label{cons:positive-mean}\\
 S_N&=N^2+O(N),& B_N&=A+O(N^{-1/2}).\label{cons:shape-limit}
\end{align}
Let $U$ be the matrix of quotient-Hilbert-space vectors
$U_{ij}=(O_{ij}-M_{N,ij})\psi_{N,A}$, and put
\begin{equation}\label{cons:fluctuation-definition}
 \sigma_N^2=\sum_{i,j=1}^3\|U_{ij}\|_\eta^2,\qquad
 \delta_N^2=\sum_{i,j=1}^3
   \big\|(M_N^{-1/2}UM_N^{-1/2})_{ij}\big\|_\eta^2.
\end{equation}
Then $\sigma_N=O(N^{3/2})$ and $\delta_N=O(N^{-1/2})$.
\end{corollary}

\begin{proof}
For each entry, Cauchy--Schwarz and Theorem~\ref{core:uniform-theorem} give
$|M_{N,ij}-N^2A_{ij}|\le CN^{3/2}$. A $3\times3$ matrix with entries bounded
by $c$ has operator norm at most $3c$. The lower eigenvalue bound follows
from $A\ge(7/24)I$ and, for sufficiently large common $N$,
$3CN^{-1/2}\le7/48$.

For a symmetric operator and a unit vector, centering at its expectation
minimizes the squared residual over real constants. Consequently
$\|U_{ij}\|_\eta\le CN^{3/2}$, which proves the absolute fluctuation bound.
View $U$ as a vector in the Hilbert tensor product of the numerical matrix
space with $\mathcal H_\eta$. Left and right multiplication by the fixed
numerical matrix $M_N^{-1/2}$ have product norm at most
$\|M_N^{-1/2}\|^2=1/\lambda_{\min}(M_N)$. Thus
\begin{equation}\label{cons:relative-bound}
 \delta_N\le\frac{\sigma_N}{\lambda_{\min}(M_N)}=O(N^{-1/2}).
\end{equation}
This operation uses a numerical matrix and makes no functional-calculus
claim about noncommuting Gram operators. The stronger trace estimate in
\eqref{cons:shape-limit} follows from Proposition~\ref{cons:covariance}
below. Dividing the mean estimate by that positive trace scale proves the
last assertion of \eqref{cons:shape-limit}.
\end{proof}

\begin{proposition}[Classical cofactor reconstruction]\label{cons:reconstruction}
For a positive definite $3\times3$ matrix $M$, define
\begin{equation}\label{cons:reconstruction-map}
 f(M)=\sqrt{\det M}\,M^{-1}.
\end{equation}
If $E$ is an invertible matrix of three edge vectors and $C=\operatorname{cof}E$
is the corresponding matrix of oriented area vectors, then $M=C^TC$ satisfies
$f(M)=E^TE$. Moreover, $f(tM)=t^{1/2}f(M)$ for $t>0$, and the states above obey
\begin{equation}\label{cons:metric-convergence}
 \|f(B_N(A))-f(A)\|=O(N^{-1/2})
\end{equation}
uniformly on $\mathcal K$.
\end{proposition}

\begin{proof}
The cofactor identity $C=(\det E)E^{-T}$ gives
$C^TC=(\det E)^2(E^TE)^{-1}$ and $\det(C^TC)=(\det E)^4$.
Substitution proves the reconstruction identity, including either orientation
of $E$. The homogeneity follows directly from the determinant and inverse.
By Corollary~\ref{cons:means}, $B_N$ and $A$ lie eventually in one compact
subset of the positive definite cone. The derivative of $f$ is bounded on
a slightly larger compact convex subset of that cone. The mean value
estimate and \eqref{cons:shape-limit} imply \eqref{cons:metric-convergence}.
\end{proof}

The normalization $\operatorname{tr}B_N=3$ isolates shape. Turning the scale
$S_N$ into a physical length requires an additional physical normalization;
no such normalization is part of this mathematical construction. Likewise,
$f(M_N)$ is a classical readout of an expectation matrix, not the expectation
of a newly defined quantum metric operator. At the central target $A_0$,
the construction simply specializes the same family $\psi_{N,A}$; it does
not identify that specialization with any separately prescribed packet.

\begin{proposition}[Deterministic stability of the descriptor]\label{cons:stability}
Let $M>0$ and let $E=E^T$ satisfy
$\|M^{-1/2}EM^{-1/2}\|\le r<1$. Then $M+E>0$, and every eigenvalue of
\[
 f(M)^{-1/2}f(M+E)f(M)^{-1/2}
\]
lies in the interval
\begin{equation}\label{cons:descriptor-interval}
 \left[\frac{1-r}{\sqrt{1+r}},\frac{1+r}{\sqrt{1-r}}\right].
\end{equation}
\end{proposition}

\begin{proof}
Set $R=M^{-1/2}EM^{-1/2}$. Direct substitution in
\eqref{cons:reconstruction-map} gives
\[
 f(M)^{-1/2}f(M+E)f(M)^{-1/2}
   =\sqrt{\det(I+R)}(I+R)^{-1}.
\]
If $\lambda_1,\lambda_2,\lambda_3\in[1-r,1+r]$ are the eigenvalues of
$I+R$, the corresponding eigenvalues of this matrix are
$\sqrt{\lambda_j\lambda_k/\lambda_i}$, where $\{i,j,k\}=\{1,2,3\}$.
Their extremal bounds are exactly \eqref{cons:descriptor-interval}.
\end{proof}

This deterministic perturbation statement is distinct from the
Hilbert-valued fluctuation bound \eqref{cons:relative-bound}. The latter
does not supply a simultaneous classical distribution for all six operators.

\subsection{Spectral covariance and a protected direction}

Index the six independent entries by
$\alpha\in\{11,22,33,12,13,23\}$ and write
\begin{equation}\label{cons:covariance-definition}
 \Gamma_{\alpha\beta}
 =\operatorname{Re}\eta\big((O_\alpha-M_\alpha)\psi,
                           (O_\beta-M_\beta)\psi\big).
\end{equation}
This real covariance matrix is positive semidefinite, even though the
operators need not commute.

\begin{proposition}[Diagonal and total covariance]\label{cons:covariance}
The diagonal multipliers $O_{ii}=\rho_i^2$ imply
\begin{align}
 (N-\tfrac14)^2&\le S_N\le(N+\tfrac14)^2,\label{cons:trace-interval}\\
 \sum_{i=1}^3\Gamma_{ii,ii}&\le\frac34N^2,\label{cons:diagonal-variance}\\
 \operatorname{tr}\Gamma&\le\frac34N^2+3C^2N^3,
 &\sigma_N^2&\le\frac34N^2+6C^2N^3.\label{cons:total-variance}
\end{align}
\end{proposition}

\begin{proof}
The normalized state defines the probability measure
\begin{equation}\label{cons:spectral-law}
 d\mu_{N,A}(\rho)=
 \frac{\|I_\rho v_{N,A}(\rho)\|_2^2}{\|v_{N,A}\|_\eta^2}\,d\Pi(\rho).
\end{equation}
Its support lies in $|\rho_i-Na_i(A)|\le1/4$. Thus the numerical diagonal
means and variances are those of the scalar random variables $\rho_i^2$
under this one measure. Since $\sum_{i=1}^3a_i^2=3$ and
$\sum_{i=1}^3a_i\le3$, pointwise bounds on $\frac13\sum_{i=1}^3\rho_i^2$
give \eqref{cons:trace-interval}. The interval occupied by $\rho_i^2$ has
width $Na_i$, so its variance is at most $N^2a_i^2/4$. This proves
\eqref{cons:diagonal-variance}. The off-diagonal centered residuals have
squared norm at most $C^2N^3$. Counting them once in $\operatorname{tr}\Gamma$
and twice in $\sigma_N^2$ gives \eqref{cons:total-variance}.
\end{proof}

We next record a quotient identity. It is an identity of induced Gram
operators on the common test domain; it does not assert that individual
rotation or boost generators act on the quotient.

\begin{lemma}[Total Casimir identity]\label{cons:casimir-identity}
On the original common quotient domain,
\begin{equation}\label{cons:sum-off-diagonal}
 O_{12}+O_{13}+O_{23}
 =\frac{\rho_4^2-\rho_1^2-\rho_2^2-\rho_3^2-2}{2}.
\end{equation}
\end{lemma}

\begin{proof}
Haar invariance of the absolutely convergent orbit map gives
$I_\rho T_\rho(h)u=I_\rho u$. Differentiation on the smooth test space
therefore gives $I_\rho X_{\mathrm{tot}}w=0$ for each total Lie algebra
generator and each test vector $w$ occurring below. In any fixed component,
$[K_{\mathrm{tot}}^a,K_4^a]=[J_{\mathrm{tot}}^a,J_4^a]=0$.
Expanding $(K_{\mathrm{tot}}-K_4)^2-(J_{\mathrm{tot}}-J_4)^2$ and moving
total components to the left consequently shows that the total Casimir
of legs $1,2,3$ equals that of leg $4$ after applying $I_\rho$.
The single-leg convention is $K_i^2-J_i^2=\rho_i^2+1$.
Expanding the three-leg expression gives
$\sum_{i=1}^3(\rho_i^2+1)+2\sum_{i<j\le3}O_{ij}=\rho_4^2+1$,
which is \eqref{cons:sum-off-diagonal}. Each differentiated vector remains
in the original common domain, so every step is justified before passage
to the quotient.
\end{proof}

\begin{proposition}[A protected off-diagonal covariance direction]\label{cons:protected}
Let $\Gamma_{\mathrm{off}}$ be the $3\times3$ covariance of
$(O_{12},O_{13},O_{23})$, and let $s=(1,1,1)^T/\sqrt3$. Then
\begin{align}
 \operatorname{Var}_\psi(O_{12}+O_{13}+O_{23})
 &\le\frac{N^2}{16}\Big(\sum_{i=1}^4a_i\Big)^2,\label{cons:protected-var}\\
 \left\|\frac{\Gamma_{\mathrm{off}}}{N^3}s\right\|
 &\le\frac{C(3+\sqrt{9/8})}{4\sqrt N}.\label{cons:protected-vector}
\end{align}
In particular every limit of the bounded matrices
$N^{-3}\Gamma_{\mathrm{off}}$ annihilates $s$.
\end{proposition}

\begin{proof}
The multiplier on the right of \eqref{cons:sum-off-diagonal} ranges over an
interval of width at most $(N/2)\sum_{i=1}^4a_i$. The variance bound for a
bounded real variable proves \eqref{cons:protected-var}. Also
$s^T\Gamma_{\mathrm{off}}s=\operatorname{Var}(O_{12}+O_{13}+O_{23})/3$
and $\|\Gamma_{\mathrm{off}}\|\le\operatorname{tr}\Gamma_{\mathrm{off}}
\le3C^2N^3$. For a positive semidefinite matrix $G$,
$\|Gs\|^2\le\|G\|s^TGs$. Apply this inequality to
$G=N^{-3}\Gamma_{\mathrm{off}}$, then use
$\sum_{i=1}^4a_i\le3+\sqrt{9/8}$.
\end{proof}

This conclusion is asymptotic. It does not impose rank two on the
finite-$N$ off-diagonal covariance matrix.

\subsection{A small-label obstruction and the fourth leg}

\begin{proposition}[Fixed spectral support cannot produce scale divergence]\label{cons:fixed-support}
Fix a label box $0\le\rho_i\le R_i$. Every finite Gram word preserves this
spectral support. Any normalized vector obtained within that support has
\begin{equation}\label{cons:fixed-scale-bound}
 S\le\frac{R_1^2+R_2^2+R_3^2}{3}.
\end{equation}
Thus a construction restricted to a fixed label box cannot have $S\to\infty$.
\end{proposition}

\begin{proof}
The Gram operators contain angular derivatives and multiplication by
spectral labels, with no derivatives in $\rho$. They therefore preserve
the stated support, as do finite compositions. The exact identity
$O_{ii}=\rho_i^2$ and the probability measure defined as in
\eqref{cons:spectral-law} give \eqref{cons:fixed-scale-bound}.
\end{proof}

\begin{proposition}[General small-label control]\label{cons:small-label}
For any normalized vector in the original common test domain whose spectral
support obeys $\rho_4^2\le R_4^2$, its numerical three-leg mean matrix satisfies
\begin{equation}\label{cons:small-label-bound}
 \lambda_{\min}(M)\le\frac{R_4^2-2}{3}.
\end{equation}
Thus $R_4^2<2$ forces a negative direction, while $R_4^2=2$ excludes positive
definiteness.
\end{proposition}

\begin{proof}
Let $e=(1,1,1)^T$. The diagonal identity and
\eqref{cons:sum-off-diagonal} give $e^TMe=\langle\rho_4^2\rangle-2$.
The Rayleigh quotient at $e/\sqrt3$ proves the bound.
\end{proof}

The label restriction is essential. This proposition does not exclude
positive mean matrices for unrestricted external labels, and it is fully
compatible with Theorem~\ref{core:uniform-theorem}.

\begin{proposition}[The ten Gram insertions and numerical inertia]\label{cons:ten-gram}
On the same unrestricted four-leg test space define, for $1\le a,b\le4$,
\[
 Q_{aa}=K_a^2-J_a^2-I=\rho_a^2,
 \qquad Q_{ab}=K_a\cdot K_b-J_a\cdot J_b\quad(a\ne b).
\]
These ten symmetric insertions preserve the common domain and descend to
the quotient. On that domain,
\begin{equation}\label{cons:row-sum}
 \sum_{b=1}^4Q_{ab}=-I.
\end{equation}
If the three-leg numerical mean $M$ of a normalized state is positive
definite, the full numerical mean is
\begin{equation}\label{cons:four-gram}
 G_4=\begin{pmatrix}
 M&-Me-e\\
 -e^TM-e^T&e^TMe+2
 \end{pmatrix}.
\end{equation}
It has inertia $(3,1,0)$ and the exact eigenpair
$G_4\mathbf1_4=-\mathbf1_4$. For the family of the main theorem, all ten
residuals are $O(N^{3/2})$ about the rank-three classical matrix
$\widetilde A=[I\mid-e]^TA[I\mid-e]$.
\end{proposition}

\begin{proof}
The finite-word, symmetry and null-space arguments for the six operators
in Proposition~\ref{core:common-domain} apply verbatim after relabeling any pair
of legs. No restriction on the fourth leg's angular harmonics was imposed.
This proves the domain assertion before the additional insertions are used.
For a fixed component, commute $K_a$ past $K_{\mathrm{tot}}$, and similarly
for $J_a$. The commutators with the same component vanish. The differentiated
Haar identity used in Lemma~\ref{cons:casimir-identity} then yields
$I_\rho\sum_bQ_{ab}u=-I_\rho u$, proving \eqref{cons:row-sum}.
The first three row identities determine the off-diagonal block of
\eqref{cons:four-gram}; the fourth determines its lower-right entry.

The Schur complement of $M$ in $G_4$ equals
\[
 e^TMe+2-(Me+e)^TM^{-1}(Me+e)=-4-e^TM^{-1}e<0.
\]
Congruence reduction therefore gives three positive and one negative
eigenvalue. The row-sum identity supplies the exact negative eigenpair.
Finally, in the quotient,
$Q_{i4}=-I-\sum_{j=1}^3O_{ij}$ and
$Q_{44}=2I+\sum_{i,j=1}^3O_{ij}$.
The six residual bounds imply bounds $1+3CN^{3/2}$ and $2+9CN^{3/2}$ for
these additional entries. Both are $O(N^{3/2})$.
\end{proof}

The inertia statement concerns the numerical expectation matrix. It makes
no assertion about a joint spectrum of the ten operators. The order-one
negative eigenvalue is also compatible with the rank-three nonnegative
classical limit $N^{-2}G_4\to\widetilde A$.

% END consequences.tex

% BEGIN regularity.tex
\section{First derivatives of the same mean map}\label{reg:section}

The uniform norm estimate alone does not imply injectivity of the numerical
readout. We now prove a first-derivative estimate for exactly the family
constructed above, without replacing its profiles or its angular cutoff.
All derivatives in $A$ are in the trace-zero symmetric tangent space to
$\mathcal K$, with its Frobenius norm. The construction and its estimates
extend to a neighborhood of this compact set, so boundary derivatives are
unambiguous.

\begin{theorem}[Uniform first-derivative control]\label{reg:c1}
For the numerical mean and normalization in \eqref{cons:mean-definition},
\begin{align}
 \|N^{-2}M_N-\mathrm{id}\|_{C^1(\mathcal K)}&\le CN^{-1/2},\label{reg:mean-rate}\\
 \|N^{-2}S_N-1\|_{C^1(\mathcal K)}&\le CN^{-1},\label{reg:trace-rate}\\
 \|B_N-\mathrm{id}\|_{C^1(\mathcal K)}&\le CN^{-1/2}.\label{reg:shape-rate}
\end{align}
The constants depend on the fixed profiles and common chart, but not on
$A$ or $N$.
\end{theorem}

\subsection{Fixed-label differentiation and transported differentiation}

Write $\Xi_A(g,x)=g s_A(x)$ for the common product chart,
$h_A(g,x)=J_A(g,x)w_A(x)$ for its combined density, and
$\mathcal B_N(g,x)=a_G(g)b_N(x)$, where $b_N(x)=\sqrt N\,b(\sqrt N x)$.
Abbreviate $u=u^\infty$ for the angular lift in formula~\eqref{core:state-definition}, so that
\begin{equation}\label{reg:angular-lift}
 u_{N,A,\rho}(\Xi_A(g,x))
 =h_A(g,x)^{-1/2}e^{-i\theta_{A,\rho}(g,x)}\mathcal B_N(g,x).
\end{equation}
There are two distinct derivatives. The derivative $D_A^\rho$ fixes the
physical configuration $q$ and the spectral label $\rho$. Once
$\rho=Na(A)+r$ has been substituted, differentiation at fixed $q,r$ is
\begin{equation}\label{reg:transport-derivative}
 D_A^r=D_A^\rho+N\sum_{i=1}^4(D_Aa_i)\partial_{\rho_i}.
\end{equation}
We keep these operations separate throughout.

\begin{lemma}[Differentiated angular and ambient bounds]\label{reg:ambient}
For every tangent vector $H$, uniformly on the spectral packet,
\begin{align}
 \|u_{N,A,\rho}\|_{H^{10}(Q)}&\le CN^{10},&
 \|D_A^\rho u_{N,A,\rho}[H]\|_{H^{10}(Q)}&\le CN^{11}\|H\|_F,
 \label{reg:h10-derivative}\\
 \|D_A^\rho\Phi_{N,A}[H]\|_\eta&\le CN\|H\|_F,&
 \|D_A^\rho(O_{ij}\Phi_{N,A})[H]\|_\eta&\le CN^3\|H\|_F.
 \label{reg:ambient-eta}
\end{align}
Also $\|O_{ij}\Phi_{N,A}\|_\eta\le CN^2$.
\end{lemma}

\begin{proof}
All required mixed $A,g,x$ jets of the chart, its inverse and its density
are bounded on the common compact collar of Proposition~\ref{core:geometry}.
The phase is linear in $\rho$, hence an angular derivative of its exponential
costs at most $O(N)$, while a derivative of the shape bump costs $O(\sqrt N)$.
The amplitude is $O(\sqrt N)$ and its angular support has volume $O(N^{-1})$.
Thus a $k$th angular derivative has supremum $O(N^{k+1/2})$ and $L^2$ norm
$O(N^k)$ for $k\le10$. A fixed-label parameter derivative adds at most one
factor $N$, including motion of the inverse chart. This proves
\eqref{reg:h10-derivative}. Since
$\partial_{\rho_i}u=-i(\partial_{\rho_i}\theta)u$ and the multiplier has
bounded angular jets, its $H^{10}$ norm is $O(N^{10})$; hence the same
$O(N^{11})$ parameter bound holds after the transport in
\eqref{reg:transport-derivative}.

The supremum majorant is not sharp enough for the ambient eta bounds, so
we derive the transport formula. Define the smooth vector field
\[
 Z_H=(d_{(g,x)}\Xi_A)^{-1}D_A\Xi_A[H].
\]
At fixed physical $q$, the product coordinates have derivative $-Z_H$.
Let $\widehat W_A$ denote multiplication by
$h_A^{1/2}e^{i\theta_{A,\rho}}$ after pullback by $\Xi_A$, the unitary
product-coordinate factor used in the orbit reduction. Direct
differentiation of \eqref{reg:angular-lift} gives
\begin{equation}\label{reg:transport-formula}
 \widehat W_A D_A^\rho u[H]
 =-Z_H\mathcal B_N
 -\left\{\tfrac12(D_A[H]-Z_H)\log h_A
       +i(D_A[H]-Z_H)\theta_{A,\rho}\right\}\mathcal B_N.
\end{equation}
Here the phase derivative fixes $\rho$. Every coefficient of $Z_H$ is
bounded by $C\|H\|_F$, and the phase term is $O(N)\|H\|_F$.

Integrate \eqref{reg:transport-formula} over the fixed compact group
support. The resulting shape function $f_H=\widehat I_A D_A^\rho u[H]$
is a sum of bounded-coefficient first derivatives of $b_N$ and multipliers
of the form $p_0(A,x)+\sum_i\rho_i p_i(A,x)$ times $b_N$. All the needed
coefficient jets are uniform and linear in $H$. Consequently
\begin{equation}\label{reg:shape-transport-bound}
 \|\partial_x^k f_H\|_2\le C_kN^{1+k/2}\|H\|_F,
 \qquad 0\le k\le2.
\end{equation}
The horizontal Gram operator from Lemma~\ref{core:horizontal-reduction}
has coefficients of order $N^2,N,1$ at differential orders $0,1,2$,
respectively. Applying it to \eqref{reg:shape-transport-bound} proves
$\|D_A^\rho u[H]\|_{\eta,\rho}\le CN\|H\|_F$ and
$\|O_{ij}D_A^\rho u[H]\|_{\eta,\rho}\le CN^3\|H\|_F$.
Applying it to $\widehat I_Au=b_N$ gives $\|O_{ij}u\|_{\eta,\rho}\le CN^2$.

It remains to differentiate the external packet. Let $F^{[i]}$ be $F_{N,A}$
with its $i$th numerator $\beta$ replaced by $\beta'$, keeping the same
denominators $2\rho_i$. At fixed $\rho$,
\begin{equation}\label{reg:packet-derivative}
 D_A^\rho F[H]=-N\sum_iD_Aa_i[H]F^{[i]},\qquad
 \|F^{[i]}\|_{L^2(d\Pi)}=\|\beta'\|_2.
\end{equation}
There is no division by $\beta$ at its zeros. The bounds above, the compact
profile supports and \eqref{reg:packet-derivative} give
\eqref{reg:ambient-eta}. At fixed $\rho$ the operator $O_{ij}$ itself is
independent of $A$, so no operator derivative is omitted.
\end{proof}

For each fixed $N$, all parameter-dependent spectral supports lie in one
compact subset of $(0,\infty)^4$. The smooth zero extensions and the Haar
majorant in Proposition~\ref{core:eta-factorization} justify differentiation of
the eta pairing, giving
\begin{equation}\label{reg:eta-product-rule}
 D_A\eta(f,g)[H]=\eta(D_A^\rho f[H],g)+\eta(f,D_A^\rho g[H]).
\end{equation}
The differentiated projected vectors are still finite harmonic vectors
with smooth compact spectral coefficients. The smooth intermediate
derivatives have compact orbit support. Thus all pairings and finite Gram
insertions used here lie in the previously established domains.

\subsection{The smooth numerical mean in moving coefficients}

Let $M_N^{\mathrm{sm}}$ be the mean computed with the unit vector $\Phi_{N,A}$.
Changing variables to $\rho=Na(A)+r$ gives the exact fixed density
\[
 |F_{N,A}|^2d\Pi=\omega(r)d^4r,\qquad
 \omega(r)=\prod_i|\beta(r_i)|^2.
\]
Consequently
\begin{equation}\label{reg:smooth-mean}
 M_{N,ij}^{\mathrm{sm}}(A)
 =\int\omega(r)\,
   \langle b_N,\mathscr D_{ij}(A,Na(A)+r)b_N\rangle_2\,d^4r,
\end{equation}
where the horizontal operator has the form
\begin{equation}\label{reg:horizontal-expansion}
 \mathscr D_{ij}(A,Na+r)=N^2V_{ij}(A,x)+N L_{1,ij}(A,r)+L_{2,ij}(A,r).
\end{equation}
Here $L_1$ has order at most one and $L_2$ has order at most two. Their
coefficients and first parameter jets are uniformly bounded. The center
identity of Lemma~\ref{core:center} and its derivative read
\[
 V_{ij}(A,0)=A_{ij},\qquad D_AV_{ij}(A,0)[H]=H_{ij}.
\]
The mixed jets therefore give
\begin{equation}\label{reg:center-jet}
 |V_{ij}(A,x)-A_{ij}|\le C|x|,\qquad
 |D_AV_{ij}(A,x)[H]-H_{ij}|\le C|x|\|H\|_F.
\end{equation}
At fixed $(r,x)$, differentiating \eqref{reg:smooth-mean} uses
$\left.\partial_A\mathscr D\right|_{\rho,x}[H]
+N\sum_i D_Aa_i[H]\,\partial_{\rho_i}\mathscr D$,
where the first term fixes $(\rho,x)$ in the transported coefficients.
For example, $\rho_i^2$ gives $2N\rho_iD_Aa_i[H]$ with leading term
$N^2H_{ii}$, which requires spectral transport.

Since the support has $|x|\le N^{-1/2}$ and
$\|\partial_x^kb_N\|_2=O(N^{k/2})$, equations
\eqref{reg:horizontal-expansion}--\eqref{reg:center-jet} yield
\begin{equation}\label{reg:moving-residual}
 \left\|\big(\mathscr D_{ij}(A,Na+r)-N^2A_{ij}\big)b_N
        \right\|_{C^1(\mathcal K;L^2(\omega\,dr\,d^2x))}
 \le CN^{3/2}.
\end{equation}
Pairing with the fixed unit function $b_N$ proves
\begin{equation}\label{reg:smooth-c1}
 \|N^{-2}M_N^{\mathrm{sm}}-\mathrm{id}\|_{C^1}\le CN^{-1/2}.
\end{equation}
For the trace, put $\mu_k=\int r^k|\beta(r)|^2dr$. The exact diagonal
formula gives, without assuming the profile is even or centered,
\begin{equation}\label{reg:smooth-trace}
 S_N^{\mathrm{sm}}=N^2+\frac{2N\mu_1}{3}\sum_{i=1}^3a_i+\mu_2,
 \qquad \|N^{-2}S_N^{\mathrm{sm}}-1\|_{C^1}\le CN^{-1}.
\end{equation}

\subsection{Differentiation of the original projection tail}

Set $t=(P_{N^3}-I)u$ and $e=v_{N,A}-\Phi_{N,A}=F_{N,A}t$.
For $0<\epsilon<1$, the strict Sobolev embedding on the eight-dimensional
compact manifold $Q$, with index $k+4+\epsilon/3$, and the complement
eigenvalue bound for the tensor cutoff imply
\begin{equation}\label{reg:ck-tail}
 \|t\|_{C^k}\le C_\epsilon N^{3k-8+\epsilon},\qquad
 \|D_A^\rho t[H]\|_{C^k}\le C_\epsilon
       N^{3k-7+\epsilon}\|H\|_F,\quad 0\le k\le2.
\end{equation}
We used \eqref{reg:h10-derivative} and the fact that $P_{N^3}$ is independent
of $A$. The triangular differential bound
\[
 \|O_{ij}h\|_\infty\le C\big(N^2\|h\|_\infty
                 +N\|h\|_{C^1}+\|h\|_{C^2}\big)
\]
is applied directly; no commutation of $O_{ij}$ with the cutoff is used.
Combining \eqref{reg:ck-tail}, \eqref{reg:packet-derivative} and the
supremum-to-eta majorant gives
\begin{equation}\label{reg:differentiated-tail}
 \begin{aligned}
  \|e\|_\eta&\le C_\epsilon N^{-8+\epsilon},&
  \|O_{ij}e\|_\eta&\le C_\epsilon N^{-2+\epsilon},\\
  \|D_A^\rho e[H]\|_\eta&\le C_\epsilon N^{-7+\epsilon}\|H\|_F,&
  \|O_{ij}D_A^\rho e[H]\|_\eta&\le C_\epsilon N^{-1+\epsilon}\|H\|_F.
 \end{aligned}
\end{equation}
For instance $D_Ae=(D_AF)t+F(D_At)$; both terms cost exactly one additional
power of $N$. These are strict, nonendpoint estimates. We may fix
$\epsilon=1/2$ in all applications.

\subsection{Transfer by eta symmetry and proof of the theorem}

Fix one Gram entry and abbreviate
$m=\eta(\Phi,O\Phi)$, $Z=\eta(v,v)$,
$\Delta m=\eta(v,Ov)-m$. Symmetry on the common domain gives the exact
identity
\begin{equation}\label{reg:mean-transfer-identity}
 \Delta m=2\operatorname{Re}\eta(e,O\Phi)+\eta(e,Oe).
\end{equation}
This places the operator on the smooth vector in the cross term. Using
Lemma~\ref{reg:ambient}, \eqref{reg:differentiated-tail} and the product rule
\eqref{reg:eta-product-rule}, we obtain
\begin{align}
 |\Delta m|&\le C_\epsilon N^{-6+\epsilon},&
 \|D_A\Delta m\|&\le C_\epsilon N^{-5+\epsilon},\label{reg:unnormalized-transfer}\\
 |Z-1|&\le C_\epsilon N^{-8+\epsilon},&
 \|D_AZ\|&\le C_\epsilon N^{-7+\epsilon}.\label{reg:norm-transfer}
\end{align}
For clarity, the two largest derivative terms in the first line have
bounds $N^{-7+\epsilon}N^2$ and $N^{-8+\epsilon}N^3$; the tail--tail
terms are smaller. For the second line use
$Z-1=2\operatorname{Re}\eta(e,\Phi)+\eta(e,e)$ and the exact identity
$\|\Phi\|_\eta=1$.

For common sufficiently large $N$, $Z$ is bounded away from zero.
Since $m,D_Am=O(N^2)$ by \eqref{reg:smooth-c1}, the formula
\[
 M_{N,ij}-m=\frac{\Delta m-m(Z-1)}{Z}
\]
proves
\begin{equation}\label{reg:normalized-transfer}
 \|M_N-M_N^{\mathrm{sm}}\|_{C^0}\le C_\epsilon N^{-6+\epsilon},
 \qquad
 \|M_N-M_N^{\mathrm{sm}}\|_{C^1}\le C_\epsilon N^{-5+\epsilon}.
\end{equation}
Equations \eqref{reg:smooth-c1}, \eqref{reg:smooth-trace} and
\eqref{reg:normalized-transfer} imply \eqref{reg:mean-rate} and
\eqref{reg:trace-rate}. Write $\widetilde M=N^{-2}M_N$ and
$\widetilde S=N^{-2}S_N$. Since $\widetilde S\ge1/2$ eventually,
\[
 B_N-A=\frac{(\widetilde M-A)-A(\widetilde S-1)}{\widetilde S}.
\]
The product and quotient rules prove \eqref{reg:shape-rate}, completing
the proof of Theorem~\ref{reg:c1}.

\begin{remark}[Which residual is differentiated]\label{reg:residual-distinction}
The $C^1$ estimate \eqref{reg:moving-residual} is in the moving coefficient
space with fixed $r$ and fixed formula $b_N(x)$. That eta-isometric
identification depends on $A$. Differentiating the full ambient vector
$(O-N^2A)\Phi$ at fixed physical configuration adds the transport and phase
terms in \eqref{reg:transport-formula}, which can cost another factor $N$.
We neither need nor assert an ambient $O(N^{3/2})$ bound for that residual
derivative. The proof uses the moving formula only for the smooth numerical
mean, and the separately derived ambient bounds only for projection transfer.
\end{remark}

\begin{corollary}[Injectivity and strict interior preimages]\label{reg:injectivity}
For all sufficiently large common $N$, $B_N$ is bi-Lipschitz onto its image.
If $A_*$ is any fixed strict interior point of $\mathcal K$, then for all
sufficiently large $N$ there is exactly one $A\in\mathcal K$ such that
$B_N(A)=A_*$.
\end{corollary}

\begin{proof}
Put $E_N=B_N-\mathrm{id}$ and $d_N=\sup_A\|D_AE_N\|$.
Theorem~\ref{reg:c1} gives $d_N\le CN^{-1/2}<1$ eventually. A segment in the
convex set $\mathcal K$ and the fundamental theorem of calculus give
\[
 (1-d_N)\|A-A'\|_F\le\|B_N(A)-B_N(A')\|_F
                   \le(1+d_N)\|A-A'\|_F.
\]
No assumption that $B_N(\mathcal K)\subseteq\mathcal K$ is required.
Let the distance of $A_*$ to the boundary of this ball in its trace-three
affine space be $d>0$. Once $\sup_A\|E_N(A)\|_F<d$, the map
$T(A)=A_*-E_N(A)$ takes $\mathcal K$ into itself and is a contraction.
Its unique fixed point is the asserted preimage. The threshold is
existential and depends on the unchanged profiles and chart constants;
no numerical value of the minimum admissible $N$ is certified.
\end{proof}

% END regularity.tex

% BEGIN native_comparison.tex
% Manuscript fragment.  Shared conventions and the main theorem are in core:*.
% All labels introduced here have prefix native:.
\section{Principal-series comparison and scalar channels}
\label{native:section}

The quotient in Proposition~\ref{core:eta-factorization} has a concrete
principal-series realization.  We identify its normalization, establish the
integral formulas on the original test domain, and transport all six Gram
operators.  The scalar internal channel is then a closed subspace of this
realization.  Its projection is an additional operation on the states of
Theorem~\ref{core:uniform-theorem}.

\subsection{The full shape space and a fixed Ward gauge}
\label{native:shape}

Throughout this section, inner products are antilinear in their first
argument.  Put
\begin{equation}
 Z=\mathbb C\setminus\{0,1\},\qquad
 \delta_i=1-i\rho_i,\qquad h_i=\widetilde h_i=\delta_i/2,
 \qquad D(z)=1+|z|^2.
 \label{native:weights}
\end{equation}
In particular the two chiral weights are equal, not complex conjugates.
The compact-to-plane unitary determined by the inverse action in
Section~\ref{core:model} is
\begin{equation}
 (U_4u)(z_1,\ldots,z_4)
 =\pi^{-2}\prod_{i=1}^4D(z_i)^{-\delta_i}u(n(z_1),\ldots,n(z_4)),
 \qquad \frac{d\Omega}{4\pi}=\frac{d^2z}{\pi D(z)^2}.
 \label{native:flat-unitary}
\end{equation}
Use the ordered cross ratio
\[
 w=\frac{(z_4-z_1)(z_2-z_3)}{(z_4-z_3)(z_2-z_1)}.
\]
A covariant four-point structure is written \(P_0(z_i)F(w,\bar w)\), where
\begin{equation}
\begin{split}
 P_0(z_i)&=\prod_{i<j}|z_i-z_j|^{2t_{ij}},\\
 (t_{12},t_{13},t_{14},t_{23},t_{24},t_{34})
 &=(-2h_1,0,0,h_1-h_2-h_3+h_4,\\
 &\hspace{35mm}h_1-h_2+h_3-h_4,-h_1+h_2-h_3-h_4).
\end{split}
\label{native:ward-prefactor}
\end{equation}
The relation with the coarea shape coordinate of
Proposition~\ref{core:eta-factorization} is the fixed multiplier
\begin{equation}
 S_\rho(w)=2^{\delta_2}(1+|w|^2)^{\delta_4-1}
 |1-w|^{\delta_1-\delta_2+\delta_3-\delta_4},
 \qquad |S_\rho(w)|=2.
 \label{native:ward-multiplier}
\end{equation}
Powers of positive real quantities in these formulas use the real logarithm.

\begin{proposition}[The completed shape image]
\label{native:full-image}
The map \(I_\rho\) induces the unitary identification
\begin{equation}
 \mathcal H_\eta
 \simeq\int_{(0,\infty)^4}^{\oplus}L^2(Z,d^2w)\,d\Pi(\rho),
 \qquad d\Pi(\rho)=\prod_{i=1}^4 4\rho_i^2\,d\rho_i .
 \label{native:eta-image}
\end{equation}
Both signs of \(\operatorname{Im}w\) occur.  In the conformal quotient
normalization of \cite{KarateevKravchukSimmonsDuffin2019}, the map
\begin{equation}
 f\longmapsto 4P_0S_\rho^{-1}f
 \label{native:quotient-isometry}
\end{equation}
is an onto isometry from a shape fiber to the Hilbert space of covariant
four-point structures with external dimensions \(\delta_i\).
\end{proposition}

\begin{proof}
The image assertion is \eqref{core:eta-completion}; its compact-orbit
lifts and Proposition~\ref{core:common-domain} give the same completion
from either original test domain.
For the normalization, fix a finite triple \(p=(p_1,p_2,p_3)\) and set
\(\Delta_p=(p_1-p_2)(p_2-p_3)(p_3-p_1)\).
Direct substitution of \eqref{native:ward-prefactor}--\eqref{native:ward-multiplier}
in the original coarea formula gives, for \(F_f=P_0S_\rho^{-1}f\),
\begin{equation}
 \|f\|_2^2
 =4\int_{\mathbb C}|\Delta_p|^2|F_f(p_1,p_2,p_3,z)|^2\,d^2z.
 \label{native:original-section-norm}
\end{equation}
The quotient pairing in \cite[(2.11), (2.13), Appendix A]{KarateevKravchukSimmonsDuffin2019}
has factor \(2^{-2}/\operatorname{vol}SO(1)=1/4\) in the same section.
Its squared norm is therefore \(1/16\) of \eqref{native:original-section-norm}.
Covariance determines a structure almost everywhere from its section value,
which also proves surjectivity of \eqref{native:quotient-isometry}.
\end{proof}

\subsection{Sewn kernels on the original test domain}
\label{native:sewing}

Set \(\alpha_i=\bar \alpha_i=i\rho_i\), and label the internal principal series by
\begin{equation}
 a=\nu+is,\qquad \bar a=-\nu+is,\qquad
 \nu\in\mathbb Z,\quad s>0,\quad \kappa=\nu^2+s^2 .
 \label{native:internal-labels}
\end{equation}
Here the bar denotes the second exponent, not complex conjugation.
For exponent pairs, write \([z]^\alpha=z^\alpha\bar z^{\bar\alpha}\);
the integer difference \(\alpha-\bar\alpha\) makes this single-valued.
Specializing the ordered kernel of
\cite[(17), (21)]{DerkachovSpiridonov2019}, with its unit scalar prefactor,
gives
\begin{equation}
\begin{split}
 W(\alpha_i,\alpha_j,a;z_i,z_j,y)
 ={}&[z_j-z_i]^{-(1+\alpha_i+\alpha_j+a)/2}
 [y-z_i]^{-(1+\alpha_i-\alpha_j-a)/2}\\
 &{}\times[z_j-y]^{-(1-\alpha_i+\alpha_j-a)/2},\\
 \overline{W(\alpha_i,\alpha_j,a)}={}&W(-\alpha_i,-\alpha_j,-a).
\end{split}
\label{native:three-point-kernel}
\end{equation}
These ordered powers retain the spin phases.  Define
\begin{align}
 K_{\rho,a}(z_i)
 &=\int_{\mathbb C}
 W(-\alpha_1,-\alpha_2,-a;z_1,z_2,y)
 W(-\alpha_3,-\alpha_4,a;z_3,z_4,y)\,d^2y,
 \label{native:four-point-kernel}\\
 K^c_{\rho,a}(q)&=\prod_iD(z_i)^{\delta_i}K_{\rho,a}(z_i),\qquad
 \Xi_{\rho,a}(w)=S_\rho(w)\frac{K_{\rho,a}(z_i)}{P_0(z_i)}.
 \label{native:compact-shape-kernel}
\end{align}
The last quotient depends only on \(w,\bar w\).  The first internal leg has
dimension \(1+is\) and spin \(\nu\); the second is its dual.

\begin{lemma}[Absolute sewing]
\label{native:absolute-sewing}
With \(dm_4=\prod_i d\Omega_i/(4\pi)\),
\begin{equation}
 \|K^c_{\rho,a}\|_{L^1(dm_4)}\leq\pi^5 .
 \label{native:kernel-L1}
\end{equation}
For every bounded original angular test, the five-point sewn integral is
absolutely convergent and defines
\begin{align}
 c_u(\rho;\nu,s)
 &=\int_{\mathbb C^4}\overline{K_{\rho,a}(z_i)}(U_4u)(z_i)\,d^8z
 =\pi^2\int_{(S^2)^4}\overline{K^c_{\rho,a}(q)}u(q)\,dm_4(q),
 \label{native:raw-coefficient}\\
 |c_u(\rho;\nu,s)|&\leq \pi^7\|u_\rho\|_\infty,\qquad
 c_u(\rho;\nu,s)=\pi^2\langle\Xi_{\rho,a},I_\rho u\rangle_{L^2(Z)} .
 \label{native:coefficient-shape}
\end{align}
The last integral is absolutely convergent on this test domain.
\end{lemma}

\begin{proof}
On the unitary line the modulus of \eqref{native:three-point-kernel} is
\((|z_i-z_j||z_i-y||z_j-y|)^{-1}\).
For the full chordal distance \(d_{ij}=|n_i-n_j|\), stereographic
compactification therefore gives
\begin{equation}
 |K^c_{\rho,a}(q)|\leq
 16\int_{S^2}
 \frac{d\Omega_y}{d_{12}d_{1y}d_{2y}d_{34}d_{3y}d_{4y}}.
 \label{native:five-point-bound}
\end{equation}
The triangle integral
\[
 J(y)=\int_{(S^2)^2}\frac{d\Omega_1d\Omega_2}{d_{12}d_{1y}d_{2y}}
\]
equals \(2\pi^4\).  To justify both its finiteness and this value, use
\(C_t(n,m)=(1-2t\,n\cdot m+t^2)^{-1/2}\), \(0<t<1\).
Its degree-\(\ell\) spherical-harmonic eigenvalue is
\(4\pi t^\ell/(2\ell+1)\); hence the regularized triangle is
\[
 J_t(y)=16\pi^2\sum_{\ell\geq0}\frac{t^{3\ell}}{(2\ell+1)^2}
 \longrightarrow 2\pi^4.
\]
Fatou's lemma first gives \(J(y)<\infty\).
For \(t\geq1/2\), \(C_t(n,m)\leq\sqrt2/|n-m|\), so dominated convergence
then proves equality.  Tonelli's theorem applied to
\eqref{native:five-point-bound} yields
\[
 \frac{16}{(4\pi)^4}\int_{S^2}J(y)^2\,d\Omega_y=\pi^5.
\]
This estimate holds with the absolute value taken before the \(y\)
integration; it proves the required five-point Fubini statement as well.
Equation~\eqref{native:flat-unitary} gives the factor \(\pi^2\) in
\eqref{native:raw-coefficient}.
Covariance and the fixed gauge give
\(W_\rho K^c_{\rho,a}(g,w)=\Xi_{\rho,a}(w)\).
The absolute coarea change of variables then proves
\eqref{native:coefficient-shape}.
\end{proof}

For later use, let \(T_{ij,a}f=\int_{\mathbb C^2}W(\alpha_i,\alpha_j,a)f\) and
\[
 (U_{ij}f)(z_i,z_j)=
 \pi^{-1}D(z_i)^{-\delta_i}D(z_j)^{-\delta_j}f(n(z_i),n(z_j)).
\]
The same triangle estimate gives, for a bounded compact-picture pair test,
\begin{equation}
 |(T_{ij,a}U_{ij}f)(y)|
 \leq\frac{\pi^3}{1+|y|^2}\|f\|_\infty .
 \label{native:pair-bound}
\end{equation}
Consequently its literal pair transform is an \(L^2(\mathbb C,d^2y)\)
vector.  If \(u=\sum_r f_r(12)g_r(34)\), as for every finite-harmonic test,
then absolute sewing reads
\begin{equation}
 c_u(a)=\sum_r\int_{\mathbb C}
 (T_{12,a}U_{12}f_r)(y)(T_{34,-a}U_{34}g_r)(y)\,d^2y .
 \label{native:pair-contraction}
\end{equation}
This is the bilinear pairing of contragredient representations.  The
formula requires no restriction of an arbitrary auxiliary \(L^2\) field
to a diagonal in two independent spectral variables.

\subsection{Exact Plancherel normalization}
\label{native:plancherel}

We use two established harmonic-analysis inputs.  The pair transform and
its shadow-compatible completeness are
\cite[(17)--(29)]{DerkachovSpiridonov2019}.
For four-point structures we use the principal-series expansion and
orthogonality in \cite[(2.36)--(2.40)]{KarateevKravchukSimmonsDuffin2019}.
The latter explicitly excludes the possible additional discrete terms
when all external representations are scalar principal series.

\begin{theorem}[The normalized native transform]
\label{native:unitary-transform}
The coefficients \eqref{native:raw-coefficient} descend to eta classes and
extend to an onto unitary
\begin{equation}
\begin{split}
 \mathcal A_{12}:\mathcal H_\eta&\longrightarrow\mathscr H_{12},\\
 \mathscr H_{12}
 &=L^2\!\left((0,\infty)^4\times\mathbb Z\times(0,\infty),
 d\Pi(\rho)\,\frac{\nu^2+s^2}{16\pi^8}\,ds\right),\\
 (\mathcal A_{12}[u])(\rho;\nu,s)&=c_u(\rho;\nu,s).
\end{split}
\label{native:raw-unitary}
\end{equation}
In particular, on the original test domain,
\begin{equation}
 \eta(u,v)=\int d\Pi(\rho)\sum_{\nu\in\mathbb Z}\int_0^\infty
 \frac{\nu^2+s^2}{16\pi^8}
 \overline{c_u(\rho;\nu,s)}c_v(\rho;\nu,s)\,ds.
 \label{native:eta-parseval}
\end{equation}
\end{theorem}

\begin{proof}
The \(d=2\) measure of
\cite[(3.54)]{KarateevKravchukSimmonsDuffin2019}, for a signed
one-dimensional \(SO(2)\) character, is
\(\mu(1+is,\nu)=\kappa/(8\pi^3)\), with spectral differential
\(ds/(2\pi)\).  Each of our raw three-point structures has quotient
pairing \(1/4\).  Their partial-wave orthogonality therefore gives
\[
 \langle K_{\rho,a},K_{\rho,b}\rangle_{\rm quotient}
 =\frac{\pi^4}{\kappa}\delta_{\nu\nu'}\delta(s-s').
\]
By Proposition~\ref{native:full-image}, the corresponding shape norm has
an additional factor sixteen.  Orthogonality and the cited completeness
thus give the onto shape transform
\begin{equation}
\begin{split}
 (\mathcal T_\rho f)(\nu,s)&=\langle\Xi_{\rho,a},f\rangle,\\
 \|f\|_2^2&=\sum_\nu\int_0^\infty
 \frac{\nu^2+s^2}{16\pi^4}|(\mathcal T_\rho f)(\nu,s)|^2\,ds .
\end{split}
\label{native:shape-parseval}
\end{equation}
These are generalized-kernel identities, and inversion holds in \(L^2\).

Initially the coefficient pairing is immediate for compact smooth shape
functions.  For an original test \(u\), choose smooth compact coarea
cutoffs \(0\leq\chi_R(g,w)\leq1\) tending to one and set
\[
 u_R(q)=\chi_R(g(q),w(q))u(q)
\]
on the free chart, extended by zero.  Then \(u_R\) is an original smooth
test and \(I_\rho u_R\) is compact and smooth in \(w\).
The absolute bound in Proposition~\ref{core:eta-factorization} gives
\(A_u(\rho,w)=\int_G|W_\rho u(g,w)|\,dg\in L^2(d\Pi\,d^2w)\).
Thus dominated convergence proves \(Iu_R\to Iu\) in \(L^2\).
On the other hand, \eqref{native:kernel-L1} and
\(|u_R|\leq|u|\) give \(c_{u_R}\to c_u\) pointwise in the native labels.
The Hilbert transforms converge by \eqref{native:shape-parseval};
an almost-everywhere convergent subsequence identifies both limits.
Thus \(c_u=\pi^2\mathcal T_\rho I_\rho u\) on the actual domain.
This supplies the additional \(\pi^4\) in the squared-coefficient
denominator of \eqref{native:eta-parseval}.
The kernels are measurable in the external labels, as follows from the
absolutely convergent power integrals and a dense collection of compact
shape tests.  The fiberwise unitaries consequently integrate with the
unchanged measure \(d\Pi\).  Surjectivity follows from
\eqref{native:eta-image} and fiberwise completeness.
\end{proof}

\begin{remark}[Shadow and scalar normalization]
\label{native:shadow-normalization}
Shadow equivalence sends \((\nu,s)\) to \((-\nu,-s)\).  It does not remove
one sign of \(\nu\) at fixed \(s>0\).  For completeness, an explicit phase
check uses
\[
 \mathfrak a(\alpha)=\frac{\Gamma(1-\bar\alpha)}{\Gamma(\alpha)},\qquad
 A_{ij}(a)=\pi\,
 \frac{\mathfrak a((1+\alpha_i-\alpha_j-a)/2)\mathfrak a(1+a)}
      {\mathfrak a((1+\alpha_i-\alpha_j+a)/2)}.
\]
The shadow identity of \cite[(23)--(24)]{DerkachovSpiridonov2019}
implies, in the ordered convention above,
\begin{equation}
 K_{\rho,-a}=\gamma_\rho(a)K_{\rho,a},\quad
 c_u(-a)=\gamma_\rho(a)^{-1}c_u(a),\quad
 \gamma_\rho(a)=\frac{\kappa}{\pi^2}A_{12}(a)A_{34}(-a),
 \quad|\gamma_\rho(a)|=1.
 \label{native:shadow-phase}
\end{equation}
One obtains this by moving the two shadow operators through the
bilinear pairing \eqref{native:pair-contraction}; their kernels are
transpose-symmetric because \(2\nu\) is even.  Thus a full cover
\(s\in\mathbb R\) has half the measure in \eqref{native:eta-parseval} and
the constraint \eqref{native:shadow-phase}.  The auxiliary pair
Plancherel density on \(s>0\) is instead \(\kappa/(4\pi^4)\).

For \(\nu=0\), the four-point kernel of
\cite[(4.14), (6.1)]{KrasnovLouko2006}, with \(\Lambda=1+is\), is
\begin{equation}
 D_{{\rm KL},\Lambda}
 =C(\Lambda,\delta_1,\delta_2)C(2-\Lambda,\delta_3,\delta_4)K_{\rho,is},
 \label{native:KL-comparison}
\end{equation}
where
\[
 C(x,y,z)=\frac{\pi}{2}
 \frac{\Gamma((x+y+z-2)/2)\Gamma((x+y-z)/2)
       \Gamma((x+z-y)/2)\Gamma((y+z-x)/2)}
      {\Gamma(x)\Gamma(y)\Gamma(z)} .
\]
Using this scalar kernel in place of \(K_{\rho,is}\) changes the
coefficient by the conjugate of the displayed factor and changes its
spectral weight accordingly.
\end{remark}

\subsection{Gram insertions and all three pairings}
\label{native:operators}

The native transform must also identify the unbounded operators on the
declared core.  Let \(C_i^{\rm hol}=h_i(h_i-1)\) and denote by
\(C_{ij}^{\rm hol}\) the Casimir for the sum of the two chiral
representations.  The differential realization of the original Gram has
\begin{equation}
 O_{ij}^{\rm hol}
 =-(C_{ij}^{\rm hol}-C_i^{\rm hol}-C_j^{\rm hol}),\qquad
 O_{ij}=O_{ij}^{\rm hol}+O_{ij}^{\rm anti}.
 \label{native:casimir-sign}
\end{equation}
This fixes the sign and the additive constant.  Write \(\mathcal Q_{12}\)
for \(i(O_{12}^{\rm hol}-O_{12}^{\rm anti})\), a symmetric quadratic
polynomial in the same derived generators.  In the shape gauge it is
\(iS_\rho(D_{12}-\widetilde D_{12})S_\rho^{-1}\).
Here \(\widetilde D_{12}\) replaces \(w,\partial_w\) by
\(\bar w,\partial_{\bar w}\), keeping the same \(h_i\).

\begin{theorem}[Actual-core intertwining and recoupling]
\label{native:operator-transfer}
For \(u\in\mathcal D_{\mathrm{fin}}\),
\begin{align}
 \mathcal A_{12}(O_{12}u)&=m_{12}\mathcal A_{12}u,
 &m_{12}(\rho;\nu,s)
 &=\frac{s^2-\nu^2-\rho_1^2-\rho_2^2-1}{2},
 \label{native:gram-multiplier}\\
 \mathcal A_{12}(\mathcal Q_{12}u)&=\nu s\,\mathcal A_{12}u .
 \label{native:mixed-multiplier}
\end{align}
In particular the right sides belong to \(\mathscr H_{12}\).
The analogous unitary transforms \(\mathcal A_{13}\) and
\(\mathcal A_{23}\), obtained by the indicated leg permutations, give
recoupling unitaries
\[
 \mathcal R_{ij}=\mathcal A_{ij}\mathcal A_{12}^{-1},
 \qquad ij=13,23.
\]
In \(\mathscr H_{12}\), define
\begin{equation}
 \mathsf O_{ii}=M_{\rho_i^2},\qquad
 \mathsf O_{12}=M_{m_{12}},\qquad
 \mathsf O_{ij}=\mathcal R_{ij}^{-1}M_{m_{ij}}\mathcal R_{ij}
 \quad(ij=13,23).
 \label{native:all-channel-operators}
\end{equation}
With maximal multiplication domains these are self-adjoint extensions
of the transported original symmetric Grams.  They share the invariant
dense subdomain \(\mathcal A_{12}(\mathcal D_{\mathrm{fin}}/\ker\eta)\),
which is preserved by all six actions and every fixed finite word in them.
\end{theorem}

\begin{proof}
At fixed external labels a finite-harmonic vector is a finite sum of
pair tensors as in \eqref{native:pair-contraction}.  Each pair factor is
a smooth vector of the auxiliary unitary group representation.
The unitary Clebsch--Gordan intertwiner therefore intertwines its
derived enveloping-algebra action.  Its literal integral equals that
unitary transform: cut off the plane input, use auxiliary \(L^2\)
convergence, and use \eqref{native:pair-bound} for pointwise convergence;
a subsequence identifies the limits.  The same argument applies after a
Casimir insertion.

The internal chiral eigenvalues are \((a^2-1)/4\) and
\((\bar a^2-1)/4\).  Substitution in \eqref{native:casimir-sign} gives
\eqref{native:gram-multiplier} and \eqref{native:mixed-multiplier}
before the absolutely convergent pair contraction.
The inserted source vector is again in the original finite core.
Applying Theorem~\ref{native:unitary-transform} to it proves that each
displayed multiplier is in spectral \(L^2\), so this argument establishes
actual multiplication-domain membership as well as a differential
identity.  Fixed-vector harmonic approximation from
Proposition~\ref{core:common-domain}, and closedness of multiplication,
extend the identities to the smooth core.

Relabeling the legs proves the other channel identities.
Unitary conjugation of real multiplication is self-adjoint on its
maximal domain; the core identities prove the extension statement.
Invariance and the finite-word assertion follow from the corresponding
original-core properties in Proposition~\ref{core:common-domain}.
\end{proof}

No essential self-adjointness of the minimal original operators is needed
here.  Nor does \eqref{native:all-channel-operators} imply that adjacent
pair Grams commute.  The construction selects explicit native extensions
and proves their agreement on the original core.

\begin{corollary}[Full-channel transport of the semiclassical family]
\label{native:family-transfer}
Let \(\zeta_{N,A}=\mathcal A_{12}\psi_{N,A}\), with the states of
Theorem~\ref{core:uniform-theorem}.  Then
\begin{equation}
 \|\zeta_{N,A}\|_{\mathscr H_{12}}=1,\qquad
 \|(\mathsf O_{ij}-N^2A_{ij})\zeta_{N,A}\|_{\mathscr H_{12}}
 \leq CN^{3/2}
 \label{native:transported-residual}
\end{equation}
uniformly for \(A\in\mathcal K\) and \(1\leq i\leq j\leq3\).
\end{corollary}

\begin{proof}
The original once-projected vectors belong to
\(\mathcal D_{\mathrm{fin}}\).  Apply the exact unitary and core identities
to the residual in Theorem~\ref{core:uniform-theorem}.
\end{proof}

\subsection{Reflection, the scalar channel, and an even family}
\label{native:scalar}

Let \(R\) reflect every sphere variable in the plane whose stereographic
action is \(z\mapsto\bar z\); it acts linearly on function values.
The change \(g\mapsto\bar g\) preserves Haar measure and intertwines the
reflected inverse action.  The spherical measure is also preserved.
Consequently \(R\) is an eta-unitary involution, commutes with all six
Grams, and commutes with every product spherical-harmonic cutoff.
Write \(P_+=(1+R)/2\).

\begin{proposition}[An actual even finite-harmonic family]
\label{native:parity-family}
For all sufficiently large \(N\),
\begin{equation}
 \psi^+_{N,A}=\frac{P_+\psi_{N,A}}{\|P_+\psi_{N,A}\|_\eta}
 \label{native:even-family}
\end{equation}
is well-defined uniformly on \(\mathcal K\), belongs to the original
finite-harmonic domain, and satisfies all six estimates of
Theorem~\ref{core:uniform-theorem}, with a uniform change of constant.
Moreover
\begin{equation}
 \sup_{A\in\mathcal K}
 \left|\|P_+\psi_{N,A}\|_\eta^2-\frac12\right|\longrightarrow0.
 \label{native:parity-mass}
\end{equation}
\end{proposition}

\begin{proof}
The central normals of Proposition~\ref{core:geometry} obey
\(\sum_i a_i(A)q_i(A)=0\) with \(a_i(A)>0\), and
\(q_1(A),q_2(A),q_3(A)\) are linearly independent.
Four such normals cannot lie on a circle.  Indeed a circle lies in a
plane \(n\cdot q=b\), and positive weighted closure forces \(b=0\);
this would contradict the independence of the first three normals.
Thus their central cross ratio is nonreal.
Continuity and compactness give a uniform positive lower bound on its
absolute imaginary part.  The shrinking shape support of the smooth
packet \(\Phi_{N,A}\) and its reflected support are therefore disjoint,
uniformly for large \(N\).
By Proposition~\ref{core:eta-factorization},
\(\eta(\Phi_{N,A},R\Phi_{N,A})=0\).

The uniform tail estimate in Lemma~\ref{core:tail} gives
\(\|v_{N,A}-\Phi_{N,A}\|_\eta=o(1)\), while
\(\|\Phi_{N,A}\|_\eta=1\).
Expanding this cross inner product and using the eta isometry of \(R\)
shows \(\langle\psi_{N,A},R\psi_{N,A}\rangle_\eta=o(1)\)
uniformly.  Since \(P_+\) is an orthogonal projection, this proves
\eqref{native:parity-mass}.  Reflection preserves the finite-harmonic
domain and commutes with the single cutoff already used to define
\(v_{N,A}\).  Finally
\[
 (O_{ij}-N^2A_{ij})\psi^+_{N,A}
 =\frac{P_+(O_{ij}-N^2A_{ij})\psi_{N,A}}
        {\|P_+\psi_{N,A}\|_\eta},
\]
which proves the residual estimates.
\end{proof}

\begin{proposition}[The scalar subspace and its limits]
\label{native:scalar-projection}
The operator
\begin{equation}
 \Pi_0=\mathcal A_{12}^{-1}\mathbf 1_{\{\nu=0\}}\mathcal A_{12}
 \label{native:scalar-projector}
\end{equation}
is a bounded orthogonal projection in \(\mathcal H_\eta\).
It is the kernel projection of the particular self-adjoint extension
\(\mathsf Q_{12}=\mathcal A_{12}^{-1}M_{\nu s}\mathcal A_{12}\).
Its range is a proper closed subspace of the reflection-even eta space.
For the original, unsymmetrized family,
\begin{equation}
 \liminf_{N\to\infty}\inf_{A\in\mathcal K}
 \operatorname{dist}_\eta
   (\psi_{N,A},\operatorname{ran}\Pi_0)\geq\frac1{\sqrt2}.
 \label{native:scalar-distance}
\end{equation}
\end{proposition}

\begin{proof}
The multiplier construction proves boundedness and orthogonality.
For \(\nu\neq0\), the zero set of \(\nu s\) has spectral measure zero,
which proves the kernel statement.  Reflection interchanges the two
chiral exponents in \eqref{native:three-point-kernel}, sending \(\nu\)
to \(-\nu\) at fixed \(s\).  Scalar kernels are even; hence
\(\Pi_0P_+=P_+\Pi_0=\Pi_0\).

Properness can also be seen directly on smooth tests.  In the Ward
gauge the holomorphic pair operator is
\begin{equation}
 D_{12}=w(1-w)\partial_w^2+
 [1+h_1-h_2-h_3+h_4-2(1+h_1-h_2)w]\partial_w
 +2h_1(h_2-1).
 \label{native:ward-pair}
\end{equation}
Choose a reflection-even compact smooth cutoff \(\chi\) in \(Z\), equal
to one on a nonreal open patch and its reflection, and put
\(F=\chi(w+\bar w)\).  On that patch,
\begin{equation}
 (D_{12}-\widetilde D_{12})F
 =-[\,2-i(\rho_1-\rho_2)\,](w-\bar w)\neq0.
 \label{native:even-nonscalar-test}
\end{equation}
Then \(S_\rho F\), with compact smooth external-label support, has a
compact-orbit lift as in Proposition~\ref{native:full-image}; the lift
may be symmetrized.  It is in the smooth original domain, and
Theorem~\ref{native:operator-transfer} puts it in
\(\operatorname{Dom}\mathsf Q_{12}\) with nonzero image.
It is therefore an even eta vector outside \(\operatorname{ran}\Pi_0\).

Finally
\(\|\Pi_0\psi_{N,A}\|_\eta\leq\|P_+\psi_{N,A}\|_\eta\).
The Pythagorean identity for \(\Pi_0\) and
\eqref{native:parity-mass} imply \eqref{native:scalar-distance}.
\end{proof}

The distance bound concerns \(\psi_{N,A}\), not the even family
\(\psi^+_{N,A}\).  The example \eqref{native:even-nonscalar-test}
proves a proper-range statement; it does not estimate the distance of
that even family from the scalar subspace.

\subsection{A sufficient condition for scalar-projected families}
\label{native:projected-criterion}

Projection onto a fixed channel is a further construction.
The following criterion isolates exactly the additional estimates it
would require, without adding them as assumptions to the preceding
theorems.  All operators in this paragraph are the native extensions of
Theorem~\ref{native:operator-transfer}, pulled back to \(\mathcal H_\eta\).
Let \(j\) range over the six entries \(11,22,33,12,13,23\).

\begin{proposition}[Normalized projection and finite-core return]
\label{native:projection-criterion}
Suppose that the scalar mass satisfies
\[
 p_{N,A}=\|\Pi_0\psi^+_{N,A}\|_\eta>0
\]
and that
\(\Pi_0\psi^+_{N,A}\) belongs to all six Gram domains.
A sufficient uniform estimate for the normalized projections
\(\varphi_{N,A}=\Pi_0\psi^+_{N,A}/p_{N,A}\) is
\begin{equation}
 \sup_{A\in\mathcal K}
 \frac{\|\Pi_0(O_j-N^2A_j)\psi^+_{N,A}\|_\eta+
       \|[O_j,\Pi_0]\psi^+_{N,A}\|_\eta}{p_{N,A}}
 \leq C N^{3/2}\qquad\text{for every }j.
 \label{native:projection-ratio}
\end{equation}
No uniform positive lower bound on \(p_{N,A}\) is required.
If, in addition, for each \(N\) the map
\[
 A\longmapsto
 (\varphi_{N,A},O_1\varphi_{N,A},\ldots,O_6\varphi_{N,A})
\]
is continuous and takes values in the closure in
\(\mathcal H_\eta^{\,7}\) of
\[
 \{(u,O_1u,\ldots,O_6u):u\in\mathcal D_{\mathrm{fin}}/\ker\eta\},
\]
then there is a normalized finite-harmonic family
\(\widehat\varphi_{N,A}\) satisfying the same uniform
\(O(N^{3/2})\) six-Gram residual estimate.
For each \(N\), one common finite harmonic cutoff and one common compact
external-label set suffice for all \(A\in\mathcal K\).
\end{proposition}

\begin{proof}
On the stated domains,
\begin{equation}
 (O_j-N^2A_j)\varphi_{N,A}
 =\frac{\Pi_0(O_j-N^2A_j)\psi^+_{N,A}
       +[O_j,\Pi_0]\psi^+_{N,A}}{p_{N,A}}.
 \label{native:projection-identity}
\end{equation}
This proves the first assertion.  For the second, the continuous image
of compact \(\mathcal K\) is compact in the joint graph norm.
Approximate a finite cover of this image by vectors from
\(\mathcal D_{\mathrm{fin}}/\ker\eta\), and use a subordinate partition
of unity on \(\mathcal K\).
The resulting finite combination \(u_{N,A}\) has joint graph error at
most \(\delta_N=N^{-2}\), uniformly in \(A\).
The finitely many approximants have a common finite harmonic bound and
compact label support.
Since \(\mathcal K\) is bounded,
\[
 \|(O_j-N^2A_j)(u_{N,A}-\varphi_{N,A})\|_\eta
 \leq (1+N^2\sup_{\mathcal K}|A_j|)\delta_N=O(1).
\]
Moreover \(\|u_{N,A}\|_\eta\geq1-\delta_N\).
Normalizing \(u_{N,A}\) proves the assertion.
\end{proof}

The diagonal Grams and \(O_{12}\) commute with \(\Pi_0\); the adjacent
channels \(13\) and \(23\) require the estimates in
\eqref{native:projection-ratio}.  Neither positive scalar mass with these
normalized estimates nor the joint graph-closure condition has been
established here for \(\psi^+_{N,A}\).  A small mixed-Casimir residual
alone cannot supply them: the multiplier \(\nu s\) has no gap on the
complement of \(\nu=0\).
The finite-core conclusion of Proposition~\ref{native:projection-criterion}
is existential.  It imposes no \(N^3\) cutoff rate, preserves no specified
packet profile, and need not preserve exact scalar-channel membership.
These distinctions do not affect the original family theorem, its even
variant, or their full-channel unitary transport.

% END native_comparison.tex

% BEGIN discussion.tex
\section{Scope and further questions}\label{discussion:section}

The main theorem is a statement in the explicitly defined one-Haar
quotient $\mathcal H_\eta$. Its states are actual finite harmonic test
vectors before passage to that quotient. Their external spectral support
moves to scale $N$, while its profile is fixed. The angular cutoff is
applied once to construct the states; the observables are the original
uncompressed Gram operators. This distinction is what allows the
projection error and the operator domain to be controlled separately.

The full-spin transform of Theorem~\ref{native:unitary-transform} is an
isometry of this mathematical quotient. It preserves the norm of every
residual in the main theorem and identifies all six Gram actions on the
specified common domain. The maximal multiplication operators and their
unitary channel transforms give self-adjoint realizations. Equality of
their maximal domains with the graph closures of the original minimal
operators, and essential self-adjointness on that original domain, are
stronger assertions not established here.

Scalar internal spin and reflection parity are also different conditions.
Proposition~\ref{native:parity-family} constructs an actual even family
with the same semiclassical order, whereas the spin-zero projection is a
proper subspace of the even quotient. For the unsymmetrized family, the
distance bound \eqref{native:scalar-distance} rules out an interpretation
as an asymptotically scalar vector. For the even family, the remaining
question is the normalized projected residual: both the surviving mass
and the adjacent-channel residual relative to that mass matter.
Proposition~\ref{native:projection-criterion} states sufficient conditions,
including the required joint graph-domain condition. The present paper
does not replace those conditions by a parity argument.

The distinction from a physical source space is equally concrete. For
example, the Lorentzian Barrett--Crane group field theory discussed in
Ref.~\cite{JercherOritiPithis2022Cosmology} introduces simplicity and right
covariance in Section~2.1, and a further adjoint or left invariance in
Sections~3.3--3.4. Its reduced spin representation retains an internal
$(\rho_{12},\nu_{12})$ sum. Such additional constraints and reductions
require their own intertwining, domain and measure analysis. The
mathematical results above do not automatically identify our vectors
with an admissible source sector of that model, nor do they derive a
gravitational dynamics or an absolute physical metric scale.

There are useful quantitative questions within the mathematical model
itself. The proofs give an existential common threshold $N_0$, with its
dependence on fixed chart and profile constants exposed through the
estimates, but do not certify a numerical minimum. The $N^{-1/2}$ rate is
sufficient for the uniform geometry and injectivity results; optimality
is not asserted. The fixed-support obstruction in
Proposition~\ref{cons:fixed-support} explains why the moving spectral
support is necessary for the scale divergence within this type of
construction. The small-label obstruction in
Proposition~\ref{cons:small-label} and the exact negative eigenvalue of
the four-leg mean matrix provide additional consistency checks without
extending those controls into unrestricted no-go theorems.

\section{Conclusion}\label{conclusion:section}

We have constructed a uniform finite-harmonic semiclassical family for
six Lorentzian Gram insertions on a positive one-Haar quotient, over a
fixed compact five-dimensional set of shapes. The proof includes the
actual orbit geometry, common domain, phase-center identity, smooth
residual estimate and the tail of the original angular projector.
The same family yields positive numerical mean matrices, vanishing
relative fluctuations, a stable classical cofactor readout, and an
eventually injective $C^1$ shape map. Its full-spin conformal partial-wave
description is obtained with an explicit Parseval normalization and an
operator-domain comparison. The scalar-projection and physical-source
questions have precise remaining conditions and are not premises of
these results.

\section*{Declaration of AI assistance}

OpenAI ChatGPT was used extensively in developing and checking mathematical
arguments, drafting and editing the manuscript, locating and checking
bibliographic sources, and preparing computational checks. The human author
directed the research and approved the scope and limitations of the
mathematical claims in the earlier manuscript. This editorial revision
retains that scientific scope. The checks undertaken in preparing the
manuscript include internal AI-assisted analytic reviews and finite symbolic
and exact-arithmetic checks. They do not constitute independent human peer
review or full machine-formal verification of the proofs. The author is
responsible for the content and the decision to submit.

% END discussion.tex

\clearpage
\begingroup
\setlength{\bibsep}{2pt}

\endgroup
\end{document}